\documentclass{article}

\usepackage[letterpaper, margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathrsfs}
\usepackage{booktabs,tabularx,array}
\usepackage[shortlabels]{enumitem}
\usepackage[amsmath,thmmarks,framed]{ntheorem}
\usepackage{authblk}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage[numbers,square,comma,sort&compress]{natbib}
\usepackage[hyphens]{url}
\AtBeginDocument{}
\definecolor{darkgreen}{rgb}{0.0,0.5,0.0}
\usepackage[colorlinks=true,linkcolor=red,citecolor=darkgreen,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={Asymptotic domination in Cartesian products of graphs},
  pdfauthor={Xuda Ye}
}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theorembodyfont{\normalfont}
\newtheorem{remark}{Remark}
\newenvironment{proof}[1][Proof]{\par\medskip\noindent\textit{#1.}\ }{\unskip\nobreak\hfil\penalty50\hskip1em\hbox{}\nobreak\hfill$\square$\parfillskip=0pt\finalhyphendemerits=0\par\medskip}

\newcommand{\Le}{\leqslant}
\newcommand{\Ge}{\geqslant}
\newcommand{\D}{\mathrm{d}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\K}{\mathbb{K}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\eps}{\varepsilon}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cS}{\mathcal{S}}

\allowdisplaybreaks[1]
\title{Asymptotic Domination in Cartesian Products of Graphs}
\author{Xuda Ye}
\affil{Department of Mathematics, Purdue University, West Lafayette, IN 47907, USA}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove that the domination number $\gamma(H)$ of a Cartesian product $H = G_1 \square \cdots \square G_n$ of finite simple graphs with average degree $\bar{d}(H) = \sum_{i=1}^n \bar{d}(G_i)$ is uniformly asymptotic to its sphere-covering scale whenever the factor maximum degrees are uniformly bounded and $\bar{d}(H) \to \infty$:
\begin{equation*}
  \frac{(1 + \bar{d}(H))\gamma(H)}{\card{V(H)}} \longrightarrow 1.
\end{equation*}
This determines the asymptotic domination number of every fixed graph power, and the underlying prefix--suffix bound yields asymptotically optimal radius-one covering codes uniformly over all alphabet sizes $q \Ge 2$ as the code length $n \to \infty$, including non-prime powers. For growing factor degrees, we determine asymptotic extremal densities under a second-moment bound and characterize convergence to one under a second-moment gap, while varying connected base graphs can approximate any prescribed sequence of nonnegative densities with vanishing error.


\end{abstract}

\section{Introduction}\label{sec:introduction}

A dominating set of a finite simple graph $G$ is a subset of $V(G)$ meeting every closed neighborhood, and its minimum cardinality is the domination number $\gamma(G)$. When $G$ has minimum degree $\delta$, the classical bound of \citet{Arnautov74} and \citet{Payan75} gives
\begin{equation*}
  \gamma(G) \Le \frac{1 + \log(\delta + 1)}{\delta + 1}\, \card{V(G)},
\end{equation*}
where all logarithms in this paper are natural. This logarithmic factor is asymptotically tight in general: \citet{HH24} showed that for each sufficiently large fixed $d$, uniform random $d$-regular graphs of large even order have normalized domination density $(1 + d)\gamma(G) / \card{V(G)}$ at least $(1 - o_d(1))\log d$ with high probability, matching the upper bound as $d \to \infty$, and \citet[Theorem~1.1]{Alon90} proved that, over all $k$-uniform hypergraphs, the supremum of the transversal number divided by the sum of the vertex and edge counts is asymptotic to $(\log k) / k$.

For Cartesian products of graphs with uniformly bounded maximum degree, this logarithmic barrier disappears as the total average degree grows. All graphs in this paper are finite and simple with at least one vertex. Write $E(G)$ for the edge set of $G$, $x \sim_G y$ for adjacency, $d_G(x)$ for the degree of $x \in V(G)$, and $N_G[x]$ for the closed neighborhood of $x$; the average degree of $G$ is
\begin{equation*}
  \bar{d}(G) := \frac{1}{\card{V(G)}} \sum_{x \in V(G)} d_G(x) = \frac{2\card{E(G)}}{\card{V(G)}}.
\end{equation*}
Write $P_m$, $C_m$, and $K_m$ for the $m$-vertex path, cycle, and complete graph. The Cartesian product is
\begin{equation*}
  H = G_1 \square \cdots \square G_n, \qquad V(H) = V(G_1) \times \cdots \times V(G_n).
\end{equation*}
Two tuples $\mathbf{x} = (x_1, \dots, x_n)$ and $\mathbf{y} = (y_1, \dots, y_n)$ are adjacent precisely when they agree outside a single coordinate $i$ where $x_i \sim_{G_i} y_i$; the empty product ($n = 0$) is a single vertex, and we write $G^{\square n}$ for the $n$-fold power of $G$. Because each edge of $H$ changes one coordinate, every tuple $\mathbf{x} = (x_1, \dots, x_n) \in V(H)$ has degree
\begin{equation*}
  d_H(\mathbf{x}) = \sum_{i=1}^n d_{G_i}(x_i).
\end{equation*}
Hence the average degree is additive across factors and the mean closed-neighborhood size is $1 + \bar{d}(H)$; we define the normalized domination density by
\begin{equation}\label{eq:density}
  \bar{d}(H) = \sum_{i=1}^n \bar{d}(G_i), \qquad
  \cD(H) := \frac{(1 + \bar{d}(H))\gamma(H)}{\card{V(H)}}.
\end{equation}
In a regular graph, every closed neighborhood has size $1 + \bar{d}(H)$, so counting yields $\cD(H) \Ge 1$, and achieving $\cD(H) \to 1$ means that the aggregate overlap among closed neighborhoods of a dominating set is asymptotically negligible. When some factors are irregular, centers of a dominating set may have closed neighborhoods much larger than $1 + \bar{d}(H)$: on $P_3^{\square n}$ the largest closed neighborhoods are nearly twice the smallest, and a single center dominates a star of average degree less than two. Thus even the lower bound $\liminf \cD(H) \Ge 1$ requires control of atypical high-degree vertices, while the upper bound must still cover unusually low-degree vertices.

\subsection{Overview of main results}\label{subsec:results}

Our main results are stated in full in Sections~\ref{sec:products}--\ref{sec:examples} and formally verified in Lean~4 (Section~\ref{sec:verification}).

For products with uniformly bounded factor maximum degree $\Delta \Ge 1$, Theorem~\ref{thm:products} proves that, uniformly over all Cartesian products $H = G_1 \square \cdots \square G_n$ whose factors have maximum degree at most $\Delta$ (with no restriction on factor orders, connectivity, or isolated vertices),
\begin{equation*}
  \cD(H) = \frac{(1 + \bar{d}(H))\gamma(H)}{\card{V(H)}} \longrightarrow 1
  \qquad (\bar{d}(H) \to \infty).
\end{equation*}
Together with its underlying suffix-repair bound (Proposition~\ref{prop:partial}), Theorem~\ref{thm:products} yields three main corollaries:
\begin{itemize}
\setlength{\itemsep}{2pt}
\item For every fixed graph $G$, Corollary~\ref{cor:powers}(a) establishes $\cD(G^{\square n}) \to 1$ and, whenever $\card{E(G)} > 0$,
\begin{equation*}
  \gamma(G^{\square n}) \sim \frac{\card{V(G)}^{n+1}}{2n\card{E(G)}}
  \qquad (n \to \infty),
\end{equation*}%
in particular $\gamma(P_3^{\square n}) \sim 3^{n+1}/(4n)$. For arbitrary products of paths $P_{m_1} \square \cdots \square P_{m_n}$ with $m_i \Ge 2$, Corollary~\ref{cor:powers}(b) proves uniformly
\begin{equation*}
  \gamma(P_{m_1} \square \cdots \square P_{m_n})
  \sim \frac{\prod_{i=1}^n m_i}{1 + 2\sum_{i=1}^n (1 - 1/m_i)}
  \qquad (n \to \infty).
\end{equation*}
\item Two words in $K_q^{\square n}$ are adjacent precisely when they differ in one coordinate, so a radius-one covering code is a dominating set of $K_q^{\square n}$. Write $K_q(n, 1) := \gamma(K_q^{\square n})$ for the minimum size of such a code. Proposition~\ref{prop:partial} without a degree cap gives Corollary~\ref{cor:codes}(a) uniformly for integers $q \Ge 2$,
\begin{equation*}
  \frac{(1 + n(q - 1)) K_q(n, 1)}{q^n} \longrightarrow 1
  \qquad (n \to \infty),
\end{equation*}%
resolving the covering half of the non-prime-power problem of \citet[p.~12, Section~1, Problem~1]{Soloveva09}, including $q = 6, 10, 12$ where finite-field Hamming constructions fail. Corollary~\ref{cor:codes}(b) extends this to mixed Hamming graphs $H = K_{q_1} \square \cdots \square K_{q_n}$ ($q_i \Ge 1$), giving $\cD(H) \to 1$ whenever $\max_i (q_i - 1) / (1 + \bar{d}(H)) \to 0$ (taking the maximum to be $0$ for the empty product).
\item For connected factors of bounded maximum degree $\Delta \Ge 1$, Corollary~\ref{cor:connected} proves the same uniform limit for the connected domination number $\gamma_c(H)$ (minimum size of a connected dominating set):
\begin{equation*}
  \frac{(1 + \bar{d}(H))\gamma_c(H)}{\card{V(H)}} \longrightarrow 1
  \qquad (\bar{d}(H) \to \infty),
\end{equation*}%
generalizing \citet{Griggs21} on hypercubes to $\gamma_c(G^{\square n}) \sim \gamma(G^{\square n})$ for every fixed connected~$G$.
\end{itemize}

When factor degrees grow with $\bar{d}(H)$, take each product with its factor list and define
\begin{equation*}
  E_2(H) := \sum_{i=1}^n \frac{1}{\card{V(G_i)}} \sum_{x \in V(G_i)} d_{G_i}(x)^2.
\end{equation*}
For a positive rational $\mu$, an integer $D \Ge 1$, and a real $R \Ge 1$, let $\cC(\mu, D)$ and $\cM(\mu, R)$ be the classes of Cartesian products of average degree $\mu$ with a degree cap or a moment budget:
\begin{equation*}
  \begin{aligned}
    \cC(\mu, D) &:= \bigl\{H = G_1 \square \cdots \square G_n : \bar{d}(H) = \mu,\; d_{G_i}(x) \Le D \text{ for all } i \text{ and } x \in V(G_i)\bigr\}, \\
    \cM(\mu, R) &:= \bigl\{H = G_1 \square \cdots \square G_n : \bar{d}(H) = \mu,\; E_2(H) \Le R\mu\bigr\}.
  \end{aligned}
\end{equation*}
Theorem~\ref{thm:extrema} determines the extremal densities to vanishing relative error uniformly over integers $D \Ge 1$ and reals $R \Ge 1$ as $\mu \to \infty$ through positive rationals:
\begin{equation*}
  \sup_{H \in \cC(\mu, D)} \cD(H) \sim 1 + (1 + \mu) e^{-\mu / D}, \quad
  \sup_{H \in \cM(\mu, R)} \cD(H) \sim 1 + (1 + \mu) e^{-\mu / R}, \quad
  \inf_{H \in \cM(\mu, R)} \cD(H) \sim f(R - 1),
\end{equation*}
where
\begin{equation*}
  f(s) :=
  \begin{cases}
    1 - s/4, & 0 \Le s \Le 2, \\
    1/s, & s > 2.
  \end{cases}
\end{equation*}
Corollary~\ref{cor:thresholds} gives the exact uniform-convergence thresholds: $\cD(H) \to 1$ uniformly on $\cC(\mu, D)$ if and only if
\begin{equation*}
  \frac{\mu}{D} - \log(1 + \mu) \longrightarrow +\infty,
\end{equation*}
and uniformly on $\cM(\mu, R)$ if and only if $R \to 1$.

For any sequence of products with $\bar{d}(H) > 0$ satisfying the second-moment gap $\bar{d}(H)^2 / E_2(H) - \log\bigl({1 + \bar{d}(H)}\bigr) \to +\infty$, low-degree obstructions vanish and the remaining obstruction is a nonvanishing total surplus from the open neighborhoods of high-degree letters in individual factors. Writing $N_i(S) := \{v \in V(G_i) : v \sim_{G_i} u \text{ for some } u \in S\}$ for the union of open neighborhoods of $S \subseteq V(G_i)$ (which may intersect $S$), Theorem~\ref{thm:criterion} proves the factor-level equivalence
\begin{equation*}
  \cD(H) \longrightarrow 1
  \quad\Longleftrightarrow\quad
  \sum_{i=1}^n \max_{S \subseteq V(G_i)}
    \frac{\card{N_i(S)} - (1 + \delta)\bigl(1 + \bar{d}(H)\bigr)\card{S}}{\card{V(G_i)}} \longrightarrow 0
  \quad \text{for every fixed } \delta > 0.
\end{equation*}

Finally, Section~\ref{sec:examples} establishes that the extremal envelopes can fail to be attained (Propositions~\ref{prop:nonattainment} and~\ref{prop:no-min}) and that standard local degree data alone cannot predict $\lim \cD(G_n^{\square n})$: Proposition~\ref{prop:pairs} constructs connected graph sequences with identical degree sequences, identical endpoint-degree edge counts, and identical joint distributions of vertex degree and maximum neighbor degree, yet different limiting densities. Moreover, fixing $G$ is essential even under connectivity: for every $\eps > 0$ and all sufficiently large $n$ (depending only on $\eps$), Theorem~\ref{thm:values} approximates every real $r \Ge 0$ within $\eps$ by $\cD(G^{\square n})$ for a connected graph $G$ of order at least $n$ (a tree for $0 \Le r \Le 1$), and in particular for every target sequence $r_n \Ge 0$ constructs connected graphs $G_n$ of order at least $\max(2, n)$ (trees whenever $r_n \Le 1$) satisfying
\begin{equation*}
  \cD(G_n^{\square n}) - r_n \longrightarrow 0 \qquad (n \to \infty).
\end{equation*}

\subsection{Proof mechanism and paper organization}\label{subsec:overview}

Selecting every vertex independently with the same probability and repairing uncovered vertices individually incurs the classical logarithmic inflation when one seeks an expected uncovered fraction of order $1/\bigl(1 + \bar{d}(H)\bigr)$ or smaller. In a Cartesian product $A \square B$, by contrast, all words sharing an uncovered prefix can be repaired collectively by placing a dominating set of $B$ on their fiber. Accordingly, we color $V(A)$ with roughly $\bar{d}(A)$ labels so that a typical vertex of $A$ sees almost every label in its open neighborhood; choosing a uniform label covers every word whose prefix sees that label and leaves only a small mean fraction of uncovered prefixes to be repaired on $B$. Iterating this prefix--suffix splitting drives the remainder cost to an arbitrarily high power of $D / (1 + \bar{d}(A))$, where $D$ bounds the factor degrees in $A$.

Because independent uniform labeling misses at least an asymptotic fraction $e^{-1}$ of colors on average when the label count matches $\bar{d}(A) \to \infty$, we instead start with an oversized two-part alphabet over an auxiliary characteristic-two finite field (independent of the factor graphs, so its order need not match any original alphabet size) and iteratively combine blocks of coordinates to compress the second-label count per block at arbitrarily small relative loss. Each compression step lifts block moves to affine line translations in the long coordinate (with prescribed shifts in the remaining state coordinates) over an extension field and assigns colors via two random greedy matchings on auxiliary linear hypergraphs: the first covers almost all eligible unreserved states without line collisions, and the second recycles labels at reserved states whose competing arrivals were thinned into an exclusion table. Moving along a graph edge modifies the exclusion table in only one block, while the matching at the destination queries a bounded expected number of blocks independently of the second-alphabet size; averaging over a random translation bounds the fraction of affected moves by a constant divided by the number of blocks, enabling iteration across blocks of arbitrarily large mean degree.

The rest of the paper is organized as follows. Section~\ref{sec:related} reviews prior work on covering codes, domination in graph products, and hypergraph matching. Section~\ref{sec:notation} collects standing conventions and global notation. Section~\ref{sec:matching} develops the query-local random greedy matching for linear hypergraphs. Section~\ref{sec:compression} carries out the finite-field label compression and iteration. Section~\ref{sec:products} proves the suffix-repair estimate together with Theorem~\ref{thm:products} and Corollaries~\ref{cor:powers}--\ref{cor:connected}. Section~\ref{sec:extrema} proves Theorem~\ref{thm:extrema} and Corollary~\ref{cor:thresholds}, Section~\ref{sec:criterion} proves Theorem~\ref{thm:criterion}, and Section~\ref{sec:examples} proves nonattainment, the paired-graph comparison, and Theorem~\ref{thm:values}. Section~\ref{sec:verification} summarizes the Lean~4 formalization, and Section~\ref{sec:conclusion} concludes with a discussion of the results, methods, and open problems.

\section{Related work}\label{sec:related}

Table~\ref{tab:comparison} summarizes how our main asymptotic estimates compare with prior work across covering codes and Cartesian products of graphs, where $D := \max_i (q_i - 1)$ (taken to be $0$ for the empty product) for mixed Hamming graphs, $Q_n := K_2^{\square n}$ denotes the $n$-dimensional hypercube, and $c$ denotes a universal constant in the product domination inequality.

\begin{table}[!htb]
\centering
\small
\setlength{\tabcolsep}{3.6pt}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Setting} & \textbf{Prior bound} & \textbf{This paper} & \textbf{Reference} \\
\midrule
General $d$-regular $G$ & $\cD(G) \Le (1 + o(1))\log d$ (tight) & N/A & \citep{Arnautov74,Payan75,HH24} \\
$K_q^{\square n}$, prime power $q$ & $\cD(K_q^{\square n}) \to 1$ (uniform in $q$) & Included in Cor.~\ref{cor:codes} & \citep{BL84,KP88}; Cor.~\ref{cor:codes} \\
$K_q^{\square n}$, non-prime-power $q$ & $\limsup \cD(K_q^{\square n}) \Le 2$ ($5/4$ at $q = 6$) & $\cD(K_q^{\square n}) \to 1$ (uniform in $q$) & \citep{CHLL97,KP88}; Cor.~\ref{cor:codes} \\
Mixed $K_{q_1} \square \cdots \square K_{q_n}$ & Compatible perfect codes & $\cD(H) \to 1$ ($D/(1 + \bar{d}(H)) \to 0$) & \citep{Lindstrom75,Etzion25}; Cor.~\ref{cor:codes} \\
Cycles $C_{k_1} \square \cdots \square C_{k_n}$ & $\cD(C_k^{\square n}) \to 1$ (fixed $k$) & Uniform in $k_i \Ge 3$ & \citep{KS95,FR23,KP88}; Thm.~\ref{thm:products} \\
Grids $P_{m_1} \square \cdots \square P_{m_n}$ & Exact for $n = 2$, $m_i \Ge 16$ & $\cD(H) \to 1$ ($m_i \Ge 2$, $n \to \infty$) & \citep{GPRT11}; Cor.~\ref{cor:powers} \\
Powers $G^{\square n}$, fixed $G$ & $\gamma(G^{\square n}) \Ge c^{n-1}\gamma(G)^n$ ($n \Ge 1$) & $\cD(G^{\square n}) \to 1$ & \citep{CS00,Steiner26,AK26}; Cor.~\ref{cor:powers} \\
Connected, fixed $G$ & $\gamma_c(Q_n) \sim 2^n / n$ & $\gamma_c(G^{\square n}) \sim \gamma(G^{\square n})$ & \citep{Griggs21}; Cor.~\ref{cor:connected} \\
\bottomrule
\end{tabular}
\caption{Asymptotic domination and radius-one covering density regimes for regular graphs, Hamming graphs, cycle and path products, and Cartesian powers.}
\label{tab:comparison}
\end{table}

\subsection{Covering codes}\label{subsec:rel-codes}

For prime powers $q$, binary Hamming codes \citep[Section~3]{Hamming50} and their $q$-ary parity-check extensions \citep{CHLL97} attain $\cD(K_q^{\square n}) = 1$ at sparse lengths $(q^j - 1)/(q - 1)$. In the opposite limit $q \to \infty$ at fixed $n \Ge 2$, Rodemich~\citep{Rod70} proved $\liminf_{q\to\infty}\cD(K_q^{\square n}) \Ge n/(n - 1) > 1$ (see also \citep[Theorem~3.1]{SS20}). For all lengths $n \to \infty$ at a fixed prime~power~$q$, Kabatiansky and Panchenko \citep[Theorem~6]{KP88} established $\cD(K_q^{\square n}) \to 1$ with error $O_q(\log\log n / \log n)$ via syndrome preimages and translation averaging \citep{BL84,KP88}; combining alphabet enlargement \citep[Theorem~3.1]{BL84} with alphabet surjection \citep[Corollary~5]{KP88} also yields the joint limit $n, q \to \infty$: one enlarges a fixed prime-power alphabet of size $p$ to $p\lfloor q/p\rfloor$, pulls back a suitably chosen translate via a surjection from $q$ letters, and lets $p \to \infty$, which together with the fixed-$q$ limit yields $\cD(K_q^{\square n}) \to 1$ uniformly over all prime powers $q$. For a fixed non-prime-power alphabet, however, there is no finite field of order $q$ on which to build the usual syndrome map, and passing to a smaller prime power incurs a nonvanishing density loss: prior general bounds gave only $\limsup_{n\to\infty} \cD(K_q^{\square n}) \Le 2$ \citep[Corollary~12.4.9]{CHLL97} (as cited in \citep{KSV03}) or $(q - 1)/(p - 1)$ via the largest prime power $p < q$ \citep[Corollary~5]{KP88}. Solov'eva \citep[p.~12, Section~1, Problem~1]{Soloveva09} posed the asymptotic packing and covering density problem for non-prime-power $q$. Corollary~\ref{cor:codes}(a) settles the covering half uniformly for every $q \Ge 2$; non-prime-power packing remains open and we obtain no explicit uniform rate.

For mixed Hamming spaces, classical constructions of perfect codes use abelian group or subspace partitions \citep{HS71,Lindstrom75,Etzion25}, alongside finite-length bounds and tables \citep{vanWee91,BOW04}; Corollary~\ref{cor:codes}(b) removes algebraic compatibility whenever $D/(1 + \bar{d}(H)) \to 0$. Related work studies finite-length hypercube bounds \citep{WC24,DH24} (we use the doubling construction of \citep[Lemma~1]{DH24} in Section~\ref{sec:examples}), two-block residual repair for radii $r \Ge 2$ \citep{KSV03,Shapiro26}, subfield-linear residual patching \citep{Hashimoto26}, finite parameter tables \citep{Marosi26}, and Lean~4 certificates for finite codes \citep{Florath26}.

\subsection{Domination in Cartesian products and hypergraph matching}\label{subsec:rel-products}

Vizing's conjecture \citep{Vizing68}, $\gamma(G \square H) \Ge \gamma(G)\gamma(H)$, and universal bounds $\gamma(G \square H) \Ge c\,\gamma(G)\gamma(H)$ with $c = 1/2$ \citep{CS00}, $(5 + \sqrt{73})/24$ \citep{Steiner26}, and $2/3$ \citep{AK26} iterate for $n \Ge 1$ to $c^{n-1}\gamma(G)^n$; even the conjectured bound with $c = 1$ is exponentially smaller than $\card{V(G)}^{n+1}/(2n\card{E(G)})$ whenever $G$ has an edge. We use Clark--Suen \citep[Theorem~1]{CS00} in Section~\ref{sec:examples} solely for nonattainment. Prior exact or structured product results focus on two-dimensional grids \citep{GPRT11}, meshes, tori, and regular cycle products \citep{LS90,KS95,RC95,Mollard11,FR23}. For a fixed cycle $C_k$, grouping blocks of $(p - 1)/2$ coordinates for an odd prime $p \mid k$ via \citep[Theorem~5.7 in the preprint]{FR23} (or reducing modulo four to $C_4 \simeq K_2 \square K_2$ when $4 \mid k$) and pulling back \citep{KP88} already gives $\cD(C_k^{\square n}) \to 1$, but this regular covering-map trick fails for non-regular graphs such as $P_3$ and gives no uniformity in $k$. For connected domination, Corollary~\ref{cor:connected} generalizes Griggs's hypercube theorem $\gamma_c(Q_n) \sim 2^n / n$ \citep[Theorem~4]{Griggs21} to arbitrary bounded-degree connected products. Coupon coloring \citep[Conjecture~1.3 in the preprint]{CKTV15} requires every open neighborhood to see all colors; for each fixed $q > 2$, the conjectured coloring with $(1 - o(1))(q - 1)n$ colors would imply $\cD(K_q^{\square n}) \to 1$ via a smallest color class, though not uniformity in $q$ or mixed alphabets.

Classical hypergraph matching theorems \citep{PS89,AY05} require fixed uniformity and leave an $o(1)$ uncovered fraction, so they do not apply directly to closed neighborhoods whose size grows with $1 + \bar{d}(H)$ and for which individual repair would require an uncovered fraction $o\bigl((1 + \bar{d}(H))^{-1}\bigr)$ to preserve the leading constant. Our proof instead applies a query-local random greedy matching (Section~\ref{sec:matching}) on fixed-uniformity auxiliary linear hypergraphs inside each label-compression step.

\section{Notation}\label{sec:notation}

We collect the standing conventions and principal symbols used across the rest of the paper. Every graph is finite and simple with at least one vertex, and the empty Cartesian product ($n = 0$) is a single vertex. All logarithms are natural. For a positive integer $L$, we write $[L] := \{1, \dots, L\}$. Whenever a vertex $x \in V(G)$ or tuple $\mathbf{x} = (x_1, \dots, x_n) \in V(H)$ is treated as random, it is drawn uniformly from the vertex set, so the coordinates of a uniform tuple in $H = G_1 \square \cdots \square G_n$ are independent; we write $d_G$ for the degree of a uniform random vertex in $G$ (and $d_i$ for $d_{G_i}$). We write boldface letters $\mathbf{x}, \mathbf{y}$ for tuples in a Cartesian product, $\Prob(\cdot)$ and $\E[\cdot]$ for probability and expectation (with a subscript such as $\E_x[\cdot]$ when emphasizing the averaged variable), and $\ind_E$ for the indicator of an event $E$.

For positive quantities, $f \sim g$ means $f / g \to 1$. Standard Landau notation $O(\cdot)$, $o(\cdot)$, and $\Theta(\cdot)$ is uniform over all parameters not declared fixed, and subscripts such as $O_r(\cdot)$ or $O_s(\cdot)$ indicate that the implied constant may depend on the subscripted parameters.

Throughout the proofs we work with normalized fractions alongside counts. For any graph $H$, write
\begin{equation}\label{eq:norm-frac}
  g(H) := \frac{\gamma(H)}{\card{V(H)}}, \qquad
  \cD(H) = \bigl(1 + \bar{d}(H)\bigr) g(H)
\end{equation}
for the minimum dominating fraction and normalized domination density. Table~\ref{tab:notation} lists the main notations used across multiple sections; auxiliary variables restricted to a single proof or construction are introduced locally where first used.

\begin{table}[!htb]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{symbol} & \textbf{definition} \\
\midrule
\multicolumn{2}{@{}l}{$\blacktriangleright$ \textit{graphs and Cartesian products}} \\
\addlinespace[1.5pt]
$G$, $V(G)$, $E(G)$, $\card{V(G)}$ & finite nonempty simple graph, vertex set, edge set, and order \\
$x \sim_G y$, $d_G(x)$, $N_G[x]$ & adjacency, vertex degree, and closed neighborhood $\{y \in V(G) : y = x \text{ or } {y \sim_G x}\}$ \\
$\bar{d}(G)$ & average degree $\card{V(G)}^{-1} \sum_{x \in V(G)} d_G(x) = 2\card{E(G)}/\card{V(G)}$ \\
$P_m$, $C_m$, $K_m$, $Q_n$ & $m$-vertex path, cycle, complete graph, and $n$-dimensional hypercube $K_2^{\square n}$ \\
$H = G_1 \square \cdots \square G_n$, $G^{\square n}$ & Cartesian product (single vertex for $n = 0$, with $\bar{d}(H) = \sum_{i=1}^n \bar{d}(G_i)$) and $n$-fold power \\
\midrule
\multicolumn{2}{@{}l}{$\blacktriangleright$ \textit{domination, labelings, and covering codes}} \\
\addlinespace[1.5pt]
$\gamma(H)$, $\gamma_c(H)$, $g(H)$ & domination number, connected domination number, and dominating fraction $\gamma(H)/\card{V(H)}$ \\
$\cD(H)$ & normalized domination density $(1 + \bar{d}(H))\gamma(H)/\card{V(H)} = (1 + \bar{d}(H)) g(H)$ \\
$K_q(n, 1)$ & minimum size of a $q$-ary radius-one covering code of length $n$, equal to $\gamma(K_q^{\square n})$ \\
$L_\psi$, $U_\psi(x)$, $u(\psi)$, $e(\psi)$ & label count of $\psi$, open-neighborhood label set $\{\psi(y) : y \sim_H x\}$, mean seen count, and missing count $L_\psi - u(\psi)$ \\
$\pi_B(S)$, $g(B; S)$, $g(A, B; S)$ & normalized size $\card{S}/\card{V(B)}$ and minimum relative cover size for $S \subseteq V(B)$ and $V(A) \times S$ \\
\midrule
\multicolumn{2}{@{}l}{$\blacktriangleright$ \textit{moment budgets and factor-level surplus}} \\
\addlinespace[1.5pt]
$E_2(H)$ & sum of factor degree second moments $\sum_{i=1}^n \E[d_{G_i}^2]$ \\
$\cC(\mu, D)$, $\cM(\mu, R)$ & products with average degree $\bar{d}(H) = \mu$ and factor degrees $\Le D$, or $E_2(H) \Le R\mu$ \\
$N_i(S)$, $\cS_\delta(H)$ & union of open neighborhoods in $G_i$ and factor-level open-neighborhood surplus at slack $\delta \Ge 0$ \\
\midrule
\multicolumn{2}{@{}l}{$\blacktriangleright$ \textit{probability and auxiliary notation}} \\
\addlinespace[1.5pt]
$\Prob(\cdot)$, $\E[\cdot]$, $\ind_E$, $[L]$ & probability, expectation, event indicator, and integer set $\{1, \dots, L\}$ \\
\bottomrule
\end{tabularx}
\caption{Main notations of the paper.}
\label{tab:notation}
\end{table}

We now turn to the constructive proof of the upper bound. As outlined in Subsection~\ref{subsec:overview}, covering a product without logarithmic loss relies on building nearly collision-free labelings on large state spaces while ensuring that modifying one coordinate affects the labeling only locally. Section~\ref{sec:matching} isolates the self-contained probabilistic tool behind this step: a finite random greedy matching procedure on linear hypergraphs that covers almost all vertices under a mean-square degree condition and queries only a bounded expected number of external input blocks per vertex.

\section{Random greedy matching in linear hypergraphs}\label{sec:matching}

To construct nearly collision-free labelings on large product spaces while controlling how single-coordinate changes propagate, we use a randomized hypergraph matching procedure that covers almost all live vertices under a mean-square degree assumption while its outcome at any vertex depends on only a bounded expected number of external input blocks, simultaneously across all input tables.

For nearly regular uniform hypergraphs of fixed edge size at least two and small codegrees, the existence of an almost perfect matching is due to Pippenger \citep[Theorem~1.1]{AY05}. Here we analyze a finite random greedy offer procedure on linear hypergraphs that accommodates an initial mean-square degree deviation (Lemma~\ref{lem:matching}) and yields a uniform bound on the expected number of input blocks queried to determine the status of a given vertex (Lemma~\ref{lem:queries}).

\subsection{Random offer procedure}

Fix positive integers $k$ and $b_*$, and let $N \Ge M \Ge 1$ be integers. List the at most $\Pi := b_* N M$ potential edges of a $k$-uniform linear hypergraph once each and pad the list with empty positions to length $\Pi$. Suppose there are at most $b_* N$ vertices, each of degree at most $b_* M$, and distinct potential edges share at most one vertex.

Initial data, possibly random, specify a set $V_0$ of live vertices and a set of eligible edges, every vertex of an eligible edge being initially live. At any step, an edge is active if it is eligible and all its vertices remain live. At each step, offer an independent uniform position from the padded list, with replacement, independently of the initial data. If the offered position holds an active edge, accept it and remove all its vertices; an empty position or an inactive edge has no effect. The accepted edges form a matching.

Let $V_j$ be the set of live vertices after $j$ offers and $d_j(v)$ be the number of active edges through $v \in V_j$.

\begin{lemma}\label{lem:matching}
Fix $0 < c \Le b_*$, $C_0 \Ge 0$, and $\xi > 0$. Suppose that
\begin{equation}\label{eq:initial-error}
  \E\Biggl[\sum_{v \in V_0} \bigl(d_0(v) - cM\bigr)^2\Biggr] \Le C_0 N M.
\end{equation}
There exist integers $s, M_0 \Ge 1$, depending only on $k, b_*, c, C_0, \xi$, such that $\E[\card{V_{sN}}] \Le \xi N$ for~all~$M \Ge M_0$.
\end{lemma}

\begin{proof}
Compare the active degrees with the deterministic trajectory
\begin{equation}\label{eq:trajectory}
  D_0 := cM, \qquad
  u_j := \frac{(k - 1) D_j^2}{\Pi}, \qquad
  D_{j+1} := D_j - u_j.
\end{equation}
For sufficiently large $M$ we have $(k - 1) c M / \Pi \Le 1/2$. Induction gives $0 < D_j \Le cM$ and
\begin{equation*}
  \frac{1}{D_{j+1}} - \frac{1}{D_j}
  = \frac{k - 1}{\Pi} \cdot \frac{1}{1 - (k - 1) D_j / \Pi}
  \Le \frac{2(k - 1)}{\Pi}.
\end{equation*}
In particular,
\begin{equation}\label{eq:time}
  \frac{D_j}{\Pi} \Ge \frac{1}{b_* N / c + 2(k - 1) j}.
\end{equation}

Condition on the initial data and the first $j$ offers, and write $\E_j$ for the conditional expectation. Set $x_v := d_j(v) - D_j$. For $v \in V_j$, let $\Gamma(v)$ denote the set of all other vertices belonging to active edges through $v$. Linearity implies $\card{\Gamma(v)} = (k - 1) d_j(v)$, and membership is symmetric: $w \in \Gamma(v)$ if and only if $v \in \Gamma(w)$.

Let $Y_v$ count the vertices of $\Gamma(v)$ removed at offer $j + 1$, with $Y_v := 0$ if that offer is rejected. If $v$ survives, its active degree drops by exactly $Y_v$, because the active edges through $v$ are disjoint off $v$ and the accepted edge meets each of them at most once. Each $w \in \Gamma(v)$ is removed with conditional probability $d_j(w) / \Pi$, so
\begin{equation*}
  0 \Le Y_v \Le k, \qquad
  \Pi \E_j[Y_v] = \sum_{w \in \Gamma(v)} d_j(w).
\end{equation*}
By \eqref{eq:trajectory}, it follows that
\begin{equation}\label{eq:drift}
  \Pi\bigl(u_j - \E_j[Y_v]\bigr) = -(k - 1) D_j x_v - \sum_{w \in \Gamma(v)} x_w.
\end{equation}

Define the quadratic potential
\begin{equation*}
  Z_j := \sum_{v \in V_j} \bigl(d_j(v) - D_j\bigr)^2.
\end{equation*}
For a surviving vertex the updated deviation is $x_v + u_j - Y_v$. Retaining the corresponding nonnegative squares for removed vertices as well yields
\begin{equation*}
  \E_j[Z_{j+1}]
  \Le Z_j + 2 \sum_{v \in V_j} x_v \bigl(u_j - \E_j[Y_v]\bigr) + \sum_{v \in V_j} \E_j\bigl[(u_j - Y_v)^2\bigr].
\end{equation*}
In \eqref{eq:drift}, the diagonal term becomes nonpositive after multiplying by $x_v$. For the off-diagonal terms, applying $-2 x_v x_w \Le x_v^2 + x_w^2$ and symmetry bounds the middle sum, including its factor of two, by $2(k - 1) b_* M Z_j / \Pi$. Moreover, since $N \Ge M$,
\begin{equation*}
  \Pi \E_j[Y_v^2] \Le k \card{\Gamma(v)} b_* M = O(M^2), \qquad
  \Pi u_j^2 = O(M^4 / \Pi) = O(M^2),
\end{equation*}
so the final sum is $O(N M^2 / \Pi) = O(M)$.

Taking full expectations and iterating from \eqref{eq:initial-error} gives, for every fixed integer $s \Ge 1$ and $0 \Le j \Le sN$,
\begin{equation}\label{eq:deviation}
  \E[Z_j]
  \Le \bigl(1 + 2(k - 1)/N\bigr)^j \bigl(C_0 N M + O(jM)\bigr)
  = O_s(N M).
\end{equation}
Each active edge is offered with probability $1 / \Pi$ and removes $k$ vertices. Setting $n_j := \E[\card{V_j}]$, Cauchy--Schwarz over vertices and then over the random data gives
\begin{equation*}
  n_j - n_{j+1}
  = \frac{1}{\Pi} \E\Biggl[\sum_{v \in V_j} d_j(v)\Biggr]
  \Ge \frac{D_j}{\Pi} n_j - \frac{\sqrt{b_* N \E[Z_j]}}{\Pi}.
\end{equation*}
By \eqref{eq:deviation}, the subtracted term is $O_s(M^{-1/2})$. Summing over $0 \Le j < sN$ and using $n_j \Ge n_{sN}$, $n_0 \Le b_* N$, and the decreasing lower bound \eqref{eq:time} yields
\begin{equation*}
  n_{sN} \int_0^s \frac{\D y}{b_*/c + 2(k - 1) y}
  \Le n_{sN} \sum_{j=0}^{sN-1} \frac{D_j}{\Pi}
  \Le b_* N + O_s(N M^{-1/2}).
\end{equation*}
The integral diverges as $s \to \infty$, including when $k = 1$. Choose an integer $s \Ge 1$ so that the integral exceeds $(b_* + 1)/\xi$, and then choose an integer $M_0 \Ge \max(1, 2(k - 1))$ large enough that the $O_s(N M^{-1/2})$ error is at most $N$ for all $M \Ge M_0$.
\end{proof}

\subsection{Information queried at a vertex}

Suppose part of the initial data is a table indexed by blocks. Suppose further that the remaining initial data specify, before reading the table, at most $a$ blocks for each potential edge such that agreement of two tables on those blocks guarantees identical eligibility of that edge. The padded list of potential edges stays fixed, and the same offer sequence is applied to all tables.

\begin{lemma}\label{lem:queries}
Fix a vertex $v$ and an integer $s \Ge 1$. There exists a set $\cQ(v)$ of blocks, determined without reading the table, such that agreement of two tables on $\cQ(v)$ guarantees that the same edge, if any, is accepted through $v$ in $sN$ offers. Conditionally on the initial data other than the table,
\begin{equation}\label{eq:queries}
  \E[\card{\cQ(v)}] \Le a \sum_{\ell \Ge 1} k^{\ell - 1} \frac{s^\ell}{\ell!}.
\end{equation}
\end{lemma}

\begin{proof}
Construct a set of included offers as follows: start with all offers of potential edges containing $v$, and whenever an offer is included, also include every earlier offer whose potential edge meets it, repeating until closure. Retain the offer times even if an edge is offered more than once, and define $\cQ(v)$ as the union of the block lists of all included offers.

Proceeding in chronological order, every included offer can be evaluated from the table entries on $\cQ(v)$ alone: every eligible edge starts with all its vertices live. The construction includes every earlier offer meeting that edge, so earlier decisions determine whether any of its vertices has been removed. Ineligible edges are always rejected. This proves the simultaneous determination across all tables.

Every included offer terminates a chain of strictly decreasing times beginning with an edge through $v$ in which consecutive edges intersect. For any $\ell$ specified decreasing times, expose the offers in decreasing order of time. The first contains $v$ with probability at most $b_* M / \Pi = 1/N$, and each subsequent offer intersects the previous edge with conditional probability at most $k b_* M / \Pi = k/N$. There are at most $(sN)^\ell / \ell!$ choices of $\ell$ decreasing times. Counting chains and charging at most $a$ blocks to each earliest offer proves~\eqref{eq:queries}.
\end{proof}

\subsection{Initial degree variance}

In applications of Lemma~\ref{lem:matching}, edge eligibilities incident to a live vertex are typically weakly dependent rather than mutually independent, so verifying \eqref{eq:initial-error} requires bounding the conditional variance of an active degree under bounded local overlap. The following elementary observation gives the needed second-moment bound.

\begin{lemma}\label{lem:variance}
Suppose that, conditionally on a vertex being live, its initial degree is a sum of $O(M)$ indicator variables. If discarding $O(1)$ of these indicators leaves a reduced sum with conditional mean $cM + O(1)$ and in which each remaining indicator is conditionally independent of all but $O(1)$ others taken individually, then the conditional expected squared deviation of the initial degree from $cM$ is $O(M)$.
\end{lemma}

\begin{proof}
In the variance expansion of the reduced sum, only $O(M)$ ordered pairs, including the diagonal, can have nonzero covariance, and each covariance has absolute value at most $1$. The difference between the full degree minus $cM$ and the centered reduced sum is $O(1)$, so $(x + y)^2 \Le 2x^2 + 2y^2$ finishes the proof.
\end{proof}

\section{Label compression over finite fields}\label{sec:compression}

Equipped with the query-local random greedy matching of Section~\ref{sec:matching}, we now construct open-neighborhood labelings on Cartesian products of blocks whose label count is close to the sum of the prescribed block scales while leaving a vanishing mean fraction of labels unseen (Figure~\ref{fig:compression}). Throughout this section, a block denotes a group of coordinates viewed as a single factor with its Cartesian product graph; reordering and grouping coordinates preserve adjacency, and all asymptotic estimates are uniform over the choices in each statement, with implied constants depending only on parameters declared fixed.

\begin{figure}[!htb]
\centering
\includegraphics[width=0.84\textwidth]{figures/fig1_compression.pdf}
\caption{Schematic of the finite-field label-compression pipeline: block lift into the extension-field state space $\Omega$, affine line geometry and independent marking, two-stage query-local random greedy matching, and the input and output nonzero-change capacities per block.}
\label{fig:compression}
\end{figure}

\subsection{Open-neighborhood labelings and initial step}\label{subsec:labels-init}

For a map $\psi$ on $V(H)$ taking values in a set of $L_\psi$ labels, define the set of labels seen in the open neighborhood of $x$, its mean size, and the mean number of missing labels by
\begin{equation}\label{eq:seen}
  U_\psi(x) := \{\psi(y) : y \sim_H x\}, \qquad
  u(\psi) := \E_x[\card{U_\psi(x)}], \qquad
  e(\psi) := L_\psi - u(\psi).
\end{equation}
No proper coloring condition is imposed and labels may go unused. Selecting a label uniformly at random picks on average a fraction $1/L_\psi$ of the vertices, while the mean fraction of vertices having no neighbor with that label is $e(\psi)/L_\psi$.

Let $F$ be a finite field of order $Q$ (a power of two), and put $T := Q - 1$. Assign to each vertex $x \in V(H)$ a pair of labels $P(x) \in F$ and $\chi(x) \in [L]$. For each nonzero field element $\delta \in F^\times$, define
\begin{equation}\label{eq:two}
  V_\delta(x) := \{\chi(y) : y \sim_H x,\ P(y) = P(x) + \delta\}, \qquad
  u_*(P, \chi) := \E_x\Biggl[\sum_{\delta \in F^\times} \card{V_\delta(x)}\Biggr].
\end{equation}
Knowing the source $x$ and the neighbor's first label determines $\delta$, so the joint labeling $\psi = (P, \chi)$ satisfies
\begin{equation}\label{eq:capacity}
  u_*(P, \chi) \Le u(P, \chi) \Le \bar{d}(H), \qquad
  u_*(P, \chi) \Le T L.
\end{equation}
Counting only nonzero changes $\delta \in F^\times$ ensures that every counted move changes the first label, allowing independent recoding of the second label at source and destination.

\begin{lemma}\label{lem:start}
Let $b \Ge 1$ be an integer. If a graph $H$ satisfies
\begin{equation}\label{eq:block}
  b \Le \bar{d}(H) \Le 2b, \qquad
  \E_x[d_H(x)^2] \Le 6b^2,
\end{equation}
then there exists a pair of labels $(P, \chi)$ in $F \times [b]$ with $u_*(P, \chi) \Ge (1 - 5/Q) b$.
\end{lemma}

\begin{proof}
Assign independent uniform pairs in $F \times [b]$ to all vertices. At a vertex of degree $k$, discard neighbors having the same first label and subtract at most $\binom{j}{2}$ repetitions for each joint label occurring $j$ times among the remaining neighbors. Each neighbor is discarded with probability $1/Q$, and each unordered pair of neighbors receives the same joint label with probability $1/(Qb)$ before discarding. Thus the expected contribution of a vertex of degree $k$ is at least $k - k/Q - \binom{k}{2}/(Qb)$. Averaging over $x$ and applying \eqref{eq:block} gives
\begin{equation*}
  \E[u_*(P, \chi)]
  \Ge \bar{d}(H) - \frac{\bar{d}(H)}{Q} - \frac{\E_x[d_H(x)^2]}{2Qb}
  \Ge b - \frac{2b}{Q} - \frac{3b}{Q}
  = \Bigl(1 - \frac{5}{Q}\Bigr) b.
\end{equation*}
Some deterministic realization attains at least this expectation.
\end{proof}

For large $Q$, the initial alphabet $F \times [b]$ has size $Qb$ while the mean degree is at most $2b$. The next four subsections build a single block-compression step that reduces the number of second labels per block at arbitrarily small relative loss, using a number of blocks independent of the second-alphabet size $L$.

Each input block contributes to a product state whose long coordinates lie over a characteristic-two extension field $\K / F$ and whose short coordinates track second-label shifts, so that moving along an edge translates the long coordinate along a field line whose slope is determined by the block row and first-label change, with prescribed shifts in the remaining coordinates. To reduce the number of second labels per block by a fixed proportion, we restrict the middle color coordinate to a target subset of corresponding density and reserve the complementary random fraction of states. A first random greedy matching colors almost all eligible unreserved states while forbidding line collisions, and a second matching assigns shifted colors at reserved states, requiring the competing proposal actions to belong to an exclusion table. For each fixed output and competing direction, disjointness of permitted and excluded actions prevents a proposal and a reserved arrival from producing that output simultaneously, while remaining collisions are bounded by counting pairs of marks. Finally, moving along a graph edge modifies only one block of the exclusion table, so the uniform query bound of Lemma~\ref{lem:queries} keeps the relative transfer loss bounded by a constant divided by the number of blocks, independently of $L$.

\subsection{Finite-field lines and intersections}\label{subsec:geometry}

Keep $F, Q, T$ as above, and fix $m := Q^{\ell_0}$ for a positive integer $\ell_0$. Let $\K$ be an extension field of $F$ of order $M := Q^{\ell_1}$, where $\ell_1 > \ell_0$ can be arbitrarily large. Recall that the roots of $X^M - X$ in a splitting field over $F$ form such an extension of degree $[\K : F] = \ell_1$: the derivative is $-1$, so the roots are distinct, they are closed under field operations by the Frobenius identity, and they contain $F$ since $x^Q = x$ on $F$.

Choose an $\ell_0$-dimensional $F$-subspace $K \subseteq \K$ and an element $\zeta \in \K \setminus K$. We index $m$ rows by $K$. A direction $a = (i, \delta)$ specifies a row $i \in K$ and a nonzero first-label change $\delta \in F^\times$. Set
\begin{equation}\label{eq:slopes}
  \mathcal{A} := K \times F^\times, \qquad
  r := mT, \qquad
  \lambda_a := i + \zeta\delta.
\end{equation}
The $r$ slopes $\lambda_a$ are distinct: equality with $\delta \ne \delta'$ puts $\zeta = (i' - i)/(\delta - \delta') \in K$, while $\delta = \delta'$ forces $i = i'$.

For an arbitrary positive integer $L$, define
\begin{equation}\label{eq:states}
  U := \Z / L\Z, \qquad
  Z := (\K^2)^K, \qquad
  \Omega := K \times Z \times U^K.
\end{equation}
We write a state as $Y = (h, z, c)$, calling $z$ and $c$ the long and short coordinates, respectively, and set $N := \card{\Omega}$ and $N_0 := \card{K \times Z}$. For $a = (i, \delta) \in \mathcal{A}$ and $x \in \K$, let $A_a x \in Z$ be the vector supported in row $i$ with entry $(x, \lambda_a x)$ there. Define the translation increment
\begin{equation}\label{eq:action}
  \Delta_a(x, s) := (i\delta, A_a x, s e_i), \qquad x \in \K,\quad s \in U,
\end{equation}
where $s e_i \in U^K$ has entry $s$ in row $i$ and $0$ elsewhere. We call the tuple $(a, x, s)$ an action, distinguishing actions by their indices even when a translation vanishes (for instance when $i = 0$ and $x = s = 0$).

Index $J := mM$ input blocks by $\nu = (i, v) \in K \times \K$, assigning the action $(a, x, s)$ with $a = (i, \delta)$ to
\begin{equation}\label{eq:owner}
  \nu(a, x, s) := (i, x / \delta).
\end{equation}
Thus the actions owned by block $(i, v)$ are precisely $\bigl((i, \delta), \delta v, s\bigr)$ for $\delta \in F^\times$ and $s \in U$. There are $T L$ actions per block and $r M L = J T L$ actions in total.

For $z = \bigl((u_i, v_i)\bigr)_{i \in K} \in Z$, define the row-sum functionals
\begin{equation*}
  \Sigma_1 z := \sum_{i \in K} u_i, \qquad
  \Sigma_2 z := \sum_{i \in K} v_i.
\end{equation*}
For each direction $a \in \mathcal{A}$, the line through $z$, its intersection with $\ker \Sigma_1$, and the $\Sigma_2$-value there are
\begin{equation}\label{eq:single}
  \ell_a(z) := z + A_a \K, \qquad
  C_a(z) := z - A_a(\Sigma_1 z), \qquad
  f_a(z) := \Sigma_2 z - \lambda_a \Sigma_1 z.
\end{equation}
A line in a product space with extra coordinates keeps those extra coordinates fixed, and we always specify its direction. For directions $a, b$ in different rows and $w \in \K$, put
\begin{equation}\label{eq:double}
  x_b := \frac{w - f_a(z)}{\lambda_b - \lambda_a}, \qquad
  C_{ab}(z, w) := C_a(z + A_b x_b).
\end{equation}

\begin{lemma}\label{lem:centers}
Each line has $M$ points, and lines of distinct directions meet in at most one point. The point $C_{ab}(z, w)$ is the unique element of $z + A_a \K + A_b \K$ with $\Sigma_1$-value $0$ and $\Sigma_2$-value $w$; in particular, it is invariant under exchanging $a$ and $b$ and under translating $z$ within $z + A_a \K + A_b \K$. Moreover, for $g \ne a$ both $C_a(z + A_g x)$ and $f_a(z + A_g x)$ are injective in $x \in \K$, and for $g \notin \{a, b\}$ so is $x \mapsto C_{ab}(z + A_g x, w)$.
\end{lemma}

\begin{proof}
Since $\Sigma_1(A_a x) = x$ and $\Sigma_2(A_a x) = \lambda_a x$, the map $A_a$ is injective. If $A_a x = A_g y$, applying $\Sigma_1$ yields $x = y$ and applying $\Sigma_2$ yields $x = 0$ whenever $g \ne a$. Subtracting two common points of two lines proves the intersection bound. From \eqref{eq:single},
\begin{equation}\label{eq:vary}
  f_a(z + A_g x) = f_a(z) + (\lambda_g - \lambda_a) x.
\end{equation}
For $g \ne a$ this is bijective in $x$, so $C_a(z + A_g x)$, whose $\Sigma_2$-value is $f_a(z + A_g x)$, is injective in $x$.

For a point $z + A_b x + A_a y$ to satisfy $\Sigma_1 = 0$, we must have $y = -\Sigma_1 z - x$, giving $\Sigma_2$-value $f_a(z) + (\lambda_b - \lambda_a) x$. Setting this equal to $w$ forces $x = x_b$ in \eqref{eq:double}. Because the plane $z + A_a \K + A_b \K$ and the prescribed values of $(\Sigma_1, \Sigma_2)$ are symmetric in $a, b$ and unchanged by moving $z$ within the plane, the invariance claims follow.

Finally, equality of $C_{ab}(z + A_g x, w)$ and $C_{ab}(z + A_g x', w)$ places $A_g(x - x')$ in $A_a \K + A_b \K$. Since $a$ and $b$ occupy distinct rows, if $g$ uses neither row then $x = x'$ immediately; if $g$ uses the row of $a$ or $b$, then $A_g(x - x')$ lies in $A_a \K$ or $A_b \K$, respectively, which meets $A_g \K$ only at $\{0\}$ since $g \notin \{a, b\}$, forcing $x = x'$.
\end{proof}

Call a pair $(z, w) \in Z \times \K$ regular if
\begin{equation}\label{eq:regular}
  \Sigma_1 z \ne 0, \qquad
  w \ne f_g(z) \quad \text{for every } g \in \mathcal{A}.
\end{equation}

\begin{lemma}\label{lem:regular}
At a regular pair $(z, w)$, the points $C_a(z)$ ($a \in \mathcal{A}$) and $C_{ab}(z, w)$ (over unordered pairs $\{a, b\}$ in distinct rows) are pairwise distinct. For uniform $z \in Z$, each of $\Sigma_1 z$ and $f_g(z)$ is uniform in $\K$. If $\Sigma_1 z \ne 0$, at most $r$ targets $w \in \K$ make $(z, w)$ irregular. Along a line of direction $a$ with $w$ fixed and $w \ne f_a(z)$, at most $r$ points $z'$ make $(z', w)$ irregular.
\end{lemma}

\begin{proof}
Each difference $C_a(z) - z = -A_a(\Sigma_1 z)$ is nonzero in a single row, and by Lemma~\ref{lem:centers} the vector in that row uniquely determines $a$. Each difference $C_{ab}(z, w) - z$ is nonzero in both rows of $a$ and $b$, since vanishing in one row would force $C_{ab}(z, w)$ to equal $C_a(z)$ or $C_b(z)$, contradicting \eqref{eq:regular}. Thus its support determines both rows and the vectors there determine $\{a, b\}$.

Varying a single first coordinate $u_i$ makes $\Sigma_1 z$ uniform in $\K$, and varying a single second coordinate $v_i$ makes $f_g(z)$ uniform in $\K$. For fixed $z$ with $\Sigma_1 z \ne 0$, only the $r$ values $f_g(z)$ can fail \eqref{eq:regular}. Along a line of direction $a$, $\Sigma_1$ vanishes once, $f_a$ is constant (hence never equals $w$), and each $f_g$ with $g \ne a$ takes the value $w$ once by \eqref{eq:vary}, leaving at most $1 + (r - 1) = r$ irregular points.
\end{proof}

For each direction $a$, the lines $\ell_a(z)$ partition $Z$ into $\card{Z}/M$ parts; when targets $w \in \K$ index copies of a line, at most one copy has $w = f_a(z)$.

\subsection{Two-stage matching assignment}\label{subsec:assignments}

We now construct a coloring rule assigning a triple in $K \times W \times U$ to each state $Y = (h, z, c) \in \Omega$, where $W \subseteq \K$ is a fixed target subset. Keep $F$ and $m$ fixed, and fix $0 < p, \beta < 1$. All estimates below hold for sufficiently large $M$, uniformly over all integers $L \Ge 1$. Put
\begin{equation}\label{eq:balance}
  \rho := \frac{1}{1 + (m - 1) p \beta}, \qquad
  \alpha := 1 - \rho = (m - 1) \rho p \beta,
\end{equation}
and choose fixed subsets $W_0 \subseteq W \subseteq \K$ with
\begin{equation}\label{eq:targets}
  \card{W} = \lfloor \rho M \rfloor, \qquad
  \card{W_0} = \lfloor \rho M (1 - p)^{T - 1} \rfloor.
\end{equation}
Both are nonempty for large $M$. The color set $K \times W \times U$ has size $m \card{W} L$, so the number of colors per block among the $J = mM$ blocks is at most $\rho L$.

Independently mark each point $(h, z_0) \in K \times \ker \Sigma_1$ with probability $p$. Independently across all $(h, z) \in K \times Z$ and independently of the marks, reserve each $(h, z)$ with probability $\alpha$; a reservation applies to all short vectors $c \in U^K$. Write $\Sigma c := \sum_{i \in K} c_i \in U$.

At $(h, z)$, direction $a = (i, \delta)$ proposes when $(h, C_a(z))$ is marked, assigning at $(h, z, c)$ the triple
\begin{equation}\label{eq:proposal}
  \biggl(h, f_a(z), \sum_{k \ne i} c_k\biggr).
\end{equation}
We record a proposal even when $f_a(z) \notin W$ or $(h, z)$ is reserved. For $z_0 \in \ker \Sigma_1$ we have $C_a(z_0) = z_0$ for every $a$, so the absence of proposals at $(h, z_0)$ means simply that $(h, z_0)$ is unmarked.

\paragraph{First matching (unreserved points).}
Work on $K \times Z$ without the short vector. Take point vertices $(h, z)$ and line vertices $(h, a, \ell_a(z), w)$ for $w \in W_0$. For each point $(h, z)$ and each $w \in W_0$, form a potential edge consisting of $(h, z)$ together with its $r$ line vertices, one per direction $a \in \mathcal{A}$. A point vertex is initially live if it is unreserved and receives no proposal. A line vertex of direction $a$ is initially live if no mark is placed at any of the indices
\begin{equation}\label{eq:forbidden}
  (h, C_a(z)), \qquad
  (h, C_{ab}(z, w)) \quad \text{for all $b$ in rows different from that of $a$}.
\end{equation}
By Lemma~\ref{lem:centers}, these indices are constant along the line. An edge is eligible when all its vertices are initially live. Run the offer procedure of Section~\ref{sec:matching} with independent offers.

Fix a default color in $K \times W \times U$. At every matched point $(h, z)$, assign the color $(h, w, \Sigma c)$ from its accepted edge. At an unreserved point with proposals, select the first proposing direction in a fixed order and assign its proposed triple \eqref{eq:proposal} if its middle entry lies in $W$. Assign the default color to all remaining unreserved points. These choices use the same matching and direction order for all $c \in U^K$.

\begin{lemma}\label{lem:first}
For every $\xi > 0$ there is an integer $s_0 \Ge 1$ such that, for all sufficiently large $M$, the expected number of initially live points left unmatched after $s_0 N_0$ offers is at most $\xi N_0$.
\end{lemma}

\begin{proof}
The hypergraph is $(r + 1)$-uniform and linear: distinct edges through a point have different targets $w$ and share no line vertex, while two common line vertices determine $w$ and two lines of distinct directions, hence the point by Lemma~\ref{lem:centers}. Point and line potential degrees are $\card{W_0}$ and $M$, respectively, and the vertex count is at most $(1 + r) N_0$, so we pad the edge list to $(1 + r) N_0 M$ positions.

Set $b_0 := \binom{m}{2} T^2$, the number of unordered pairs of directions in distinct rows. At a regular pair $(z, w)$, full eligibility requires an unreserved point and exactly $r + b_0$ absent marks by Lemma~\ref{lem:regular}, since $C_{ab} = C_{ba}$. We verify \eqref{eq:initial-error} with $N_0$ in place of $N$ and target degree
\begin{equation*}
  \bar{D}_0 := \rho M (1 - p)^{b_0 + T - 1}.
\end{equation*}
Consider a point $(h, z)$ with $\Sigma_1 z \ne 0$, conditioned on being live. This fixes its reservation and the absence of the $r$ single-center marks. Discard the at most $r$ irregular targets $w \in W_0$. Each remaining target yields an eligible edge with conditional probability $(1 - p)^{b_0}$, and the $b_0$ double-center marks for distinct targets are disjoint because their $\Sigma_2$-values equal their respective targets. Hence the regular indicators are conditionally independent with mean sum $\card{W_0}(1 - p)^{b_0} + O(1) = \bar{D}_0 + O(1)$ by \eqref{eq:targets}, and Lemma~\ref{lem:variance} gives conditional squared deviation $O(M)$.

Consider next a line vertex of direction $a$ with $w \ne f_a(z)$. Since at most $r$ points on the line are irregular, a regular representative exists for large $M$, and \eqref{eq:forbidden} contains exactly $1 + r - T$ distinct indices. Conditioned on the line being live, each regular point on it completes an eligible edge with probability
\begin{equation*}
  \rho (1 - p)^{r + b_0 - (1 + r - T)}
  = \rho (1 - p)^{b_0 + T - 1}
  = \frac{\bar{D}_0}{M}.
\end{equation*}
The remaining tests involve the point reservation and marks at single centers for $g \ne a$ and double centers for pairs avoiding $a$; conditioning on the line being live fixes none of these random variables. By Lemma~\ref{lem:centers}, each such center varies injectively along the line, so a given regular point shares a remaining mark with at most $(r + b_0)^2$ other points on the line, while reservations are independent. The conditional means of the regular edge indicators sum to $\bar{D}_0 + O(1)$, so Lemma~\ref{lem:variance}~gives~$O(M)$.

Points with $\Sigma_1 z = 0$ and line vertices with $w = f_a(z)$ number at most $(1 + r) N_0 / M$ altogether and each contributes $O(M^2)$ to the squared error. Summing gives $O(N_0 M)$, verifying \eqref{eq:initial-error}. Applying Lemma~\ref{lem:matching} with degree ratio $\bar{D}_0 / M$ completes the proof.
\end{proof}

\begin{lemma}\label{lem:first-loss}
Fix a row $j \in K$. Among the $N_0$ points of $K \times Z$, count the unreserved points that are neither matched nor assigned a proposal in $K \times W \times U$ from a row other than $j$. With $s_0$ as in Lemma~\ref{lem:first}, their expected fraction is at most
\begin{equation}\label{eq:first-loss}
  \xi + T p + r p \bigl(1 - \card{W}/M\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Unmatched initially live points contribute at most $\xi$ in expectation by Lemma~\ref{lem:first}. The probability that some direction in row $j$ makes a proposal is at most $Tp$. For a uniform point, each $f_a(z)$ is uniform in $\K$ by Lemma~\ref{lem:regular} and, independently of $(h, z)$, each mark has probability $p$, so summing over all $r$ directions bounds the probability of a proposal outside $W$ by $r p (1 - \card{W}/M)$. These three cases cover every counted point.
\end{proof}

\paragraph{Second matching (reserved states).}
Let $\cB$ be a random table of actions excluded from the count, such that the subsets of $\cB$ belonging to different blocks in \eqref{eq:owner} are independent, every action belongs to $\cB$ with marginal probability $\beta$, and $\cB$ is independent of the marks, reservations, and offers; no independence is assumed within a single block.

A point vertex is now a full state $Y = (h, z, c) \in \Omega$. For $\kappa \in K \setminus \{0\}$ and $w \in W$, assign to~$Y$ the~color
\begin{equation}\label{eq:second-color}
  (h + \kappa, w, \Sigma c).
\end{equation}
For each direction $a = (i, \delta) \in \mathcal{A}$, define the mated direction and long increment by
\begin{equation}\label{eq:mate}
  b = b_\kappa(a) := (i + \kappa / \delta, \delta), \qquad
  x_b = \frac{\delta}{\kappa} \bigl(w - f_a(z)\bigr).
\end{equation}
Because $\delta \in F^\times$ preserves the $F$-subspace $K$, $b$ lies in a row distinct from $i$, and $\lambda_b - \lambda_a = \kappa / \delta$ by \eqref{eq:slopes}, so $x_b$ agrees with \eqref{eq:double}. Since $\mathrm{char}(F) = 2$, $b_\kappa$ is a fixed-point-free involution on $\mathcal{A}$.

The line vertex associated with $Y, a, \kappa, w$ is $(h, c, a, \ell_a(z), \kappa, w)$. It is initially live if and only if
\begin{equation}\label{eq:tests}
  (h + \kappa, C_{ab}(z, w)) \text{ is marked} \qquad \text{and} \qquad (b, x_b, c_i) \in \cB.
\end{equation}
The tested action has direction $b$ and short parameter $c_i$ from row $i$ of $a$; by \eqref{eq:owner}, its owning block is
\begin{equation}\label{eq:test-block}
  \nu_a(Y, \kappa, w) := \biggl(i + \frac{\kappa}{\delta}, \frac{w - f_a(z)}{\kappa}\biggr).
\end{equation}
Both conditions in \eqref{eq:tests} are constant along $\ell_a(z)$, because $c$ is fixed, $f_a$ is constant along $\ell_a(z)$, and $C_{ab}$ is unchanged by Lemma~\ref{lem:centers}.

The potential edge $(Y, \kappa, w)$ consists of $Y$ and the $r$ line vertices just defined. A point vertex $Y = (h, z, c)$ is initially live if $(h, z)$ is reserved, and an edge is eligible when all its vertices are initially live. Run the offer procedure of Section~\ref{sec:matching} with fresh independent offers. At a matched reserved state assign the color \eqref{eq:second-color} from its accepted edge, and at an unmatched reserved state assign the default color.

Together, the two matchings define a coloring map $\Phi(Y, \cB) \in K \times W \times U$. One random seed, consisting of the marks, reservations, and both offer sequences, is used for all states and all tables $\cB$.

\begin{lemma}\label{lem:pair}
When $(z, w)$ is regular, the tests \eqref{eq:tests} for the potential edge $(Y, \kappa, w)$ involve exactly $r/2$ distinct marks and $r$ distinct table blocks. Conditioned on $Y$ being live, the edge is eligible with probability $p^{r/2} \beta^r$; conditioned instead on one specified line vertex being live, it is eligible with probability $\alpha p^{r/2 - 1} \beta^{r - 1}$.
\end{lemma}

\begin{proof}
Mated directions $a$ and $b_\kappa(a)$ share the same mark since $C_{ab} = C_{ba}$, and distinct unordered pairs yield distinct marks by Lemma~\ref{lem:regular}. For distinct directions $a \ne g$, the second entries of their blocks in \eqref{eq:test-block} differ by
\begin{equation*}
  \frac{f_g(z) - f_a(z)}{\kappa}
  = \frac{(\lambda_a - \lambda_g) \Sigma_1 z}{\kappa} \ne 0,
\end{equation*}
so all $r$ directions query distinct blocks, including within each mated pair. The reservation, the $r/2$ distinct marks, and the $r$ distinct table blocks are mutually independent, yielding both conditional probabilities.
\end{proof}

\begin{lemma}\label{lem:second}
For every $\xi > 0$ there exist an integer $s_1 \Ge 1$ and a constant $C_1 > 0$ such that, for all sufficiently large $M$, the expected number of unmatched reserved states after $s_1 N$ offers is at most $\xi N$. Moreover, for each $Y \in \Omega$ there is a set $\cQ(Y)$ of blocks determined by the seed alone with $\E[\card{\cQ(Y)}] \Le C_1$, such that $\Phi(Y, \cB) = \Phi(Y, \cB')$ whenever $\cB$ and $\cB'$ agree on $\cQ(Y)$. Here $s_1$, $C_1$, and the threshold on $M$ are independent of $L$ and of the joint laws within individual blocks.
\end{lemma}

\begin{proof}
The hypergraph is $(r + 1)$-uniform and linear: distinct edges through $Y$ have distinct pairs $(\kappa, w)$ and share no line vertex, while two common line vertices determine $(\kappa, w)$, $(h, c)$, and two intersecting lines of distinct directions, hence $Y$. Point and line potential degrees are $(m - 1)\card{W}$ and $M$, respectively, and the vertex count is at most $(1 + r(m - 1)) N$, so we set $b_* := 1 + rm$.

By \eqref{eq:balance}, the two conditional probabilities in Lemma~\ref{lem:pair} yield the same target degree up to rounding:
\begin{equation}\label{eq:second-degree}
  \bar{D}_1 := (m - 1)\rho M p^{r/2} \beta^r = M \alpha p^{r/2 - 1} \beta^{r - 1}.
\end{equation}
At a live point $Y$ with $\Sigma_1 z \ne 0$, fix $\kappa \in K \setminus \{0\}$ and discard the at most $r$ irregular targets $w \in W$. The remaining conditional means sum to $\rho M p^{r/2} \beta^r + O(1)$. Distinct targets use disjoint sets of marks (separated by their $\Sigma_2$-value $w$), and for each $a$ the block \eqref{eq:test-block} is injective in $w$, so each regular target shares a block with at most $r^2$ others. Lemma~\ref{lem:variance} bounds the conditional squared error for this $\kappa$ by $O(M)$. Applying Cauchy--Schwarz over the $m - 1$ choices of $\kappa$ yields conditional squared error $O(M)$ around $\bar{D}_1$ via
\begin{equation*}
  \biggl(\sum_{j=1}^{m-1} x_j\biggr)^2 \Le (m - 1) \sum_{j=1}^{m-1} x_j^2.
\end{equation*}

At a live line vertex of direction $a$ with $w \ne f_a(z)$, omit the at most $r$ irregular points on the line. The live event supplies the mark shared by $\{a, b_\kappa(a)\}$ and the block test indexed by $a$. For any regular point on the line, all remaining tests avoid that mark and block by Lemma~\ref{lem:pair}. Every remaining mark index varies injectively along the line by Lemma~\ref{lem:centers}, every remaining test block $\nu_g$ ($g \ne a$) varies injectively by \eqref{eq:vary} and \eqref{eq:test-block}, and reservations are independent across distinct $z$. Thus each regular indicator shares a remaining random input with $O_r(1)$ others, and the conditional means sum to $\bar{D}_1 + O(1)$ by \eqref{eq:second-degree}. Lemma~\ref{lem:variance} gives conditional squared deviation $O(M)$.

There are $N/M$ points with $\Sigma_1 z = 0$ and at most $r(m - 1) N/M$ line vertices with $w = f_a(z)$, each contributing $O(M^2)$ to the squared error. Because $c$ stays fixed along every line and vertex counts scale linearly in $L^m$, summing gives $O(NM)$ uniformly in $L$. Applying Lemma~\ref{lem:matching} with degree ratio $\bar{D}_1 / M$ gives~$s_1$.

Finally, the first matching does not read $\cB$. In the second matching, each potential edge queries at most $r$ blocks specified in \eqref{eq:test-block} before reading $\cB$. Applying Lemma~\ref{lem:queries} with $a = r$, $k = r + 1$, and $s = s_1$ yields a block set $\cQ(Y)$ satisfying
\begin{equation*}
  \E[\card{\cQ(Y)}] \Le C_1 := \frac{r}{r + 1} \Bigl(\exp\bigl((r + 1) s_1\bigr) - 1\Bigr),
\end{equation*}
uniformly over $Y$, $L$, and the within-block laws of $\cB$.
\end{proof}

\subsection{Arrival recovery and frozen-table count}\label{subsec:counting}

Alongside $\cB$, let $\cP$ be a random table of permitted actions disjoint from $\cB$ ($\cP \cap \cB = \varnothing$). The joint law of $(\cP, \cB)$ is independent of the seed, while $\cP$ and $\cB$ may depend on each other; we keep the assumptions on $\cB$ from Subsection~\ref{subsec:assignments}. Here both tables are fixed across all states, and for each source $X \in \Omega$ we set
\begin{equation}\label{eq:frozen}
  \widehat{U}(X) := \bigl\{\bigl(\delta, \Phi(X + \Delta_a(x, s), \cB)\bigr) : a = (i, \delta),\ (a, x, s) \in \cP\bigr\}.
\end{equation}

Each permitted action $(a, x, s) \in \cP$ produces one arrival at $Y \in \Omega$ from the source $X = Y - \Delta_a(x, s)$. We record an arrival at $Y$ in three mutually exclusive cases:
\begin{enumerate}[(1)]
\item the first matching assigned the color at $Y$;
\item a proposal assigned the color at the unreserved state $Y$, and the proposing direction has a different row from the incoming action;
\item the second matching assigned the color at $Y$.
\end{enumerate}
We call these records of kinds 1, 2, and 3, respectively, classifying by the assignment rule even if the resulting color coincides with the default color. Each record produces the output $\bigl(X, \delta, \Phi(Y, \cB)\bigr)$, so the number of distinct outputs is at most $\sum_{X \in \Omega} \card{\widehat{U}(X)}$.

For a fixed output $\bigl(X, \delta, (h_*, w, s_*)\bigr)$ with $X = (h_X, z_X, c_X)$, define the indicated row and direction by
\begin{equation}\label{eq:indicated}
  j := (h_* - h_X) / \delta, \qquad b := (j, \delta).
\end{equation}

\begin{lemma}\label{lem:recover}
At a fixed output $\bigl(X, \delta, (h_*, w, s_*)\bigr)$, a record of kind 1, if present, is the only record. Every record of kind 2 or 3 determines a direction $a = (i, \delta_a)$ with $i \ne j$ such that
\begin{equation}\label{eq:necessary}
  (h_*, C_{ab}(z_X, w)) \text{ is marked},
\end{equation}
and for each such $a$ there is at most one record of kinds 2 and 3 combined.
\end{lemma}

\begin{proof}
For a record of kind 1, the incoming direction must be $b$ and the accepted edge must contain the first-matching line vertex $(h_*, b, \ell_b(z_X), w)$. At most one such edge is accepted; it determines the destination's long coordinate, and hence the long increment by injectivity of $A_b$, while the short increment is $s_* - \Sigma c_X$.

For a direction $a = (i, \delta_a)$ with $i \ne j$, consider an arrival in direction $b$ at which $a$ makes the proposal $(h_*, w, s_*)$. By \eqref{eq:vary} and \eqref{eq:proposal}, the arrival parameters are uniquely forced to be
\begin{equation*}
  x_b = \frac{w - f_a(z_X)}{\lambda_b - \lambda_a}, \qquad
  s_b = s_* - \sum_{k \ne i} (c_X)_k,
\end{equation*}
and \eqref{eq:double} shows that this proposal requires the mark \eqref{eq:necessary}. In kind 2, choosing $a$ as the proposing direction yields $b$ as the incoming direction and puts $(b, x_b, s_b) \in \cP$, uniquely determining the record.

In kind 3, take $a = (i, \delta)$ to be the actual incoming direction. At the matched destination $Y = (h, z, c)$ we have $h = h_X + i\delta$, so the accepted edge uses $\kappa := h_* - h_X - i\delta \ne 0$ and $j = i + \kappa/\delta$, meaning $b = b_\kappa(a)$ in~\eqref{eq:mate}. Because $z - z_X \in A_a \K$, we have $f_a(z) = f_a(z_X)$ and $C_{ab}(z, w) = C_{ab}(z_X, w)$. Since short coordinates outside row $i$ are unchanged, $\Sigma c = s_*$ forces $c_i = s_b$. By \eqref{eq:tests}, this requires the mark \eqref{eq:necessary} and places $(b, x_b, s_b) \in \cB$. Because $\cP \cap \cB = \varnothing$, no record of kind 2 can occur for the same $a$. Moreover, $h$, the full vector $c$, the line $\ell_a(z_X)$, and $(\kappa, w)$ uniquely specify a line vertex of the second matching; its unique accepted edge fixes the long increment, while $c_i - (c_X)_i$ fixes the short increment, so the kind-3 record is unique for $a$.

Finally, if a kind-1 record exists, its line vertex is initially live, so \eqref{eq:forbidden} and the symmetry $C_{ba} = C_{ab}$ of Lemma~\ref{lem:centers} forbid every mark \eqref{eq:necessary} with $i \ne j$, excluding both kinds 2 and 3.
\end{proof}

\begin{proposition}\label{prop:count}
Given $\xi > 0$, choose $s_0$ and $s_1$ as in Lemmas~\ref{lem:first} and~\ref{lem:second}. For all sufficiently large $M$ and a uniform source $X \in \Omega$ independent of the seed and $(\cP, \cB)$,
\begin{equation}\label{eq:mean-count}
  \frac{\E[\card{\widehat{U}(X)}]}{r M L}
  \Ge \frac{\E[\card{\cP}]}{r M L} - Tp - r p (1 - \rho) - \binom{r}{2} p^2 - 2\xi - \frac{r(p + r + 1)}{M},
\end{equation}
uniformly over $L \Ge 1$ and all allowed laws of $(\cP, \cB)$.
\end{proposition}

\begin{proof}
There are $N\card{\cP}$ permitted arrivals in total. To bound losses at unreserved destinations, count discarded arrivals even for actions outside $\cP$. For any fixed action, translation permutes $\Omega$, so each $(h, z)$ occurs equally often as a destination; with the incoming row fixed, Lemma~\ref{lem:first-loss} bounds the expected loss divided by $N$ by \eqref{eq:first-loss}. Summing over all $rML$ actions and normalizing by $NrML$ gives the same upper bound. By Lemma~\ref{lem:second}, each unmatched reserved state loses at most $rML$ arrivals, adding at most $\xi$ to the normalized loss.

It remains to subtract duplicate records sharing the same output. Fix an output as in \eqref{eq:indicated}. At a regular pair $(z_X, w)$, the mark indices \eqref{eq:necessary} for distinct $a$ are pairwise distinct by Lemma~\ref{lem:regular}. If $\ell \Ge 2$ records produce this output, Lemma~\ref{lem:recover} implies that at least $\ell$ of these marks are present, so the excess $\ell - 1$ is bounded by the number of unordered pairs of present marks. By independence, the expected excess is at most $\binom{r}{2} p^2$.

Enlarge the output space to allow all $w \in \K$, giving $N T m M L = N r M L$ possible outputs. By Lemma~\ref{lem:regular}, at most a fraction $(r + 1)/M$ of outputs have $(z_X, w)$ irregular, and each has excess at most $r$ by Lemma~\ref{lem:recover}, adding at most $r(r + 1)/M$ to the normalized loss. Rounding $\card{W}/M \Ge \rho - 1/M$ adds at most $r p / M$ to~\eqref{eq:first-loss}. Averaging over $X$ yields \eqref{eq:mean-count}.
\end{proof}

\subsection{Edge realization and block compression}\label{subsec:realization}

We now connect the state space $\Omega$ to a product of $J = mM$ graphs $H_\nu$ indexed by $\nu = (i, v) \in K \times \K$. Suppose each $H_\nu$ carries a label pair $(P_\nu, \chi_\nu)$ in $F \times [L]$ with $u_\nu := u_*(P_\nu, \chi_\nu) \Ge \tau T L$, where $0 < \tau \Le 1 - \beta$.

Choose mutually independent uniform scalars $\theta_\nu \in F^\times$ across all blocks $\nu$ and mutually independent uniform bijections $\pi_{\nu, q} : [L] \to U$ across all pairs $(\nu, q) \in (K \times \K) \times F$, with both families independent of each other. At a product word $\mathbf{x} = (x_\nu)_\nu$, set
\begin{equation*}
  q_\nu := \theta_\nu P_\nu(x_\nu), \qquad
  t_\nu := \pi_{\nu, q_\nu}\bigl(\chi_\nu(x_\nu)\bigr), \qquad
  P'(\mathbf{x}) := \sum_\nu q_\nu.
\end{equation*}
For $\nu = (i, v)$, let $z^{(\nu)} \in Z$ vanish outside row $i$ with entry
\begin{equation}\label{eq:quadratic}
  z_i^{(\nu)} := \bigl(q_\nu v, (i q_\nu + \zeta q_\nu^2) v\bigr).
\end{equation}
Choose an independent uniform shift $\omega$ in the group $\Omega$ of \eqref{eq:states}, and define the state
\begin{equation}\label{eq:translated}
  X = X(\mathbf{x}) := \omega + \sum_{\nu = (i, v)} \bigl(i q_\nu, z^{(\nu)}, t_\nu e_i\bigr).
\end{equation}

For $a = (i, \delta) \in \mathcal{A}$, call the action $(a, \delta v, s)$ of block $\nu = (i, v)$ available at $\mathbf{x}$ if
\begin{equation}\label{eq:available}
  s \in \bigl\{\pi_{\nu, q_\nu + \delta}(\ell) - t_\nu : \ell \in V_{\delta / \theta_\nu}(x_\nu)\bigr\},
\end{equation}
where $V$ is formed from $(P_\nu, \chi_\nu)$. Independently of the preceding choices and mutually independently across all actions in all blocks, draw two independent Bernoulli random variables with success probabilities
\begin{equation}\label{eq:coins}
  \frac{\tau T L}{u_\nu} \qquad \text{and} \qquad \frac{\beta}{1 - \tau},
\end{equation}
both lying in $[0, 1]$. Place an action in $\cP(\mathbf{x})$ if it is available and its first Bernoulli variable succeeds; place it in $\cB(\mathbf{x})$ if it is not in $\cP(\mathbf{x})$ and its second Bernoulli variable succeeds. With an independent seed from Subsection~\ref{subsec:assignments}, define
\begin{equation*}
  \chi'(\mathbf{x}) := \Phi\bigl(X(\mathbf{x}), \cB(\mathbf{x})\bigr),
\end{equation*}
identifying $K \times W \times U$ with $[m \card{W} L]$ by any fixed bijection. All random choices (scalars, bijections, shift, Bernoulli variables, and seed) are drawn once for the entire product.

\begin{lemma}\label{lem:realize}
Every action $(a, \delta v, s) \in \cP(\mathbf{x})$ with $a = (i, \delta)$ is realized by an edge of the product changing $P'$ by $\delta$ and $X$ by $\Delta_a(\delta v, s)$, while changing the tables $\cP$ and $\cB$ only in block $(i, v)$. For a uniform input $\mathbf{x}$ independent of all random choices, each action belongs to $\cP$ with probability $\tau$ and to $\cB$ with probability $\beta$, the table pair $(\cP, \cB)$ has independent blocks and is independent of the seed, and $X$ is uniform in $\Omega$ independently of $(\cP, \cB)$ and the seed.
\end{lemma}

\begin{proof}
By \eqref{eq:available}, a neighbor in block $\nu = (i, v)$ shifts $(q_\nu, t_\nu)$ by $(\delta, s)$; as $\mathrm{char}(F) = 2$, \eqref{eq:quadratic} shifts by
\begin{equation*}
  \bigl(\delta v, (i\delta + \zeta \delta^2) v\bigr) = (\delta v, \lambda_a \delta v),
\end{equation*}
and the remaining coordinates of \eqref{eq:translated} change by $i\delta$ and $s e_i$, matching \eqref{eq:action}. Every other block keeps both its letter and its random data unchanged.

For a fixed action, condition on $x_\nu$, $\theta_\nu$, and $\pi_{\nu, q_\nu}$. Since $\delta \ne 0$, the bijection $\pi_{\nu, q_\nu + \delta}$ is independent and uniform, so the availability probability is $\card{V_{\delta/\theta_\nu}(x_\nu)} / L$. As $\theta_\nu$ varies, $\delta / \theta_\nu$ is uniform in $F^\times$; averaging over $\theta_\nu$ and $x_\nu$ yields $u_\nu / (T L)$ by \eqref{eq:two}. Thinning with \eqref{eq:coins} gives marginal probabilities $\tau$ for $\cP$ and $(1 - \tau)\beta / (1 - \tau) = \beta$ for $\cB$. Different blocks are mutually independent and independent of the seed, and conditioning on everything except $\omega$ fixes $(\cP, \cB)$ while making $X$ uniform in $\Omega$.
\end{proof}

\begin{lemma}\label{lem:transfer}
Evaluating $\widehat{U}(X)$ in \eqref{eq:frozen} with the frozen tables $\cP(\mathbf{x}), \cB(\mathbf{x})$ and taking $C_1$ from Lemma~\ref{lem:second}, the random labeling $(P', \chi')$ satisfies
\begin{equation}\label{eq:transfer}
  \E[u_*(P', \chi')] \Ge \E[\card{\widehat{U}(X)}] - T L C_1.
\end{equation}
\end{lemma}

\begin{proof}
For fixed random choices and input $\mathbf{x}$, select a realizing neighbor for each permitted action $e \in \cP(\mathbf{x})$ by Lemma~\ref{lem:realize}, writing $\nu(e)$ and $\Delta(e)$ for its block and increment. At that neighbor, the true second label $\chi'$ agrees with the frozen-table value in \eqref{eq:frozen} whenever $\nu(e) \notin \cQ(X + \Delta(e))$, because the tables agree outside $\nu(e)$ and Lemma~\ref{lem:second} holds simultaneously across all tables. Distinct first-label changes $\delta$ produce distinct neighbor first labels, so each exceptional action costs at most one counted pair in \eqref{eq:two}.

Count exceptions over all actions, whether permitted or not. Conditioning on everything except the shift $\omega$ fixes every $\cQ(Y)$ while making each $X + \Delta(e)$ uniform in $\Omega$. Using the fact from \eqref{eq:owner} that each block owns $T L$ actions, the expected number of exceptions over $\omega$ is
\begin{equation*}
  \frac{1}{N} \sum_{Y \in \Omega} \sum_e \ind_{\{\nu(e) \in \cQ(Y)\}}
  = \frac{T L}{N} \sum_{Y \in \Omega} \card{\cQ(Y)}.
\end{equation*}
Averaging over the seed bounds this by $T L C_1$ by Lemma~\ref{lem:second}; averaging over uniform $\mathbf{x}$ yields \eqref{eq:transfer}.
\end{proof}

Combining Proposition~\ref{prop:count} with Lemmas~\ref{lem:realize} and~\ref{lem:transfer} gives the block-compression lemma.

\begin{lemma}\label{lem:reduction}
Fix $F$, $\sigma > 0$, and $0 < \beta < 1$. There exist positive integers $J, J'$ and a real number $0 < \alpha < 1$ with $J' \Le (1 - \alpha) J$ such that the following holds. For every integer $L \Ge 1$, every $0 < \tau \Le 1 - \beta$, and any $J$ graphs each carrying a label pair in $F \times [L]$ with $u_* \Ge \tau T L$, their Cartesian product carries a label pair $(P', \chi')$ in $F \times [J' L]$ satisfying
\begin{equation}\label{eq:reduction}
  u_*(P', \chi') \Ge (\tau - \sigma\alpha) J T L.
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:realize}, Proposition~\ref{prop:count} holds with $\E[\card{\cP}] = \tau r M L$, so \eqref{eq:mean-count}, \eqref{eq:transfer}, and $r M L = J T L$ give
\begin{equation*}
  \frac{\E[u_*(P', \chi')]}{J T L}
  \Ge \tau - T p - r p (1 - \rho) - \binom{r}{2} p^2 - 2\xi - \frac{r(p + r + 1)}{M} - \frac{C_1}{J}.
\end{equation*}
For fixed $Q$ and $\beta$, take $m > 2$ to be a large power of $Q$ and set
\begin{equation*}
  p := \frac{1}{(m - 1)^2}, \qquad
  \alpha := 1 - \rho = \frac{\beta}{m - 1 + \beta},
\end{equation*}
in agreement with \eqref{eq:balance}. Since $r = mT$, the first three error terms satisfy
\begin{equation*}
  T p + r p (1 - \rho) + \binom{r}{2} p^2 = O_Q(m^{-2}),
\end{equation*}
whereas $\alpha = \Theta_{Q,\beta}(m^{-1})$. Choose $m$ large enough that this sum is less than $\sigma\alpha / 2$, then choose $\xi < \sigma\alpha / 8$, which fixes $s_0, s_1$ and $C_1$ independently of $L, \tau, M$. Finally choose $M$ large enough that Lemmas~\ref{lem:first} and~\ref{lem:second} and Proposition~\ref{prop:count} hold and the remaining error terms sum to less than $\sigma\alpha / 4$. Setting $J := mM$ and $J' := m\card{W}$ gives $1 \Le J' \Le (1 - \alpha) J$ by \eqref{eq:targets}, and a deterministic realization of $(P', \chi')$ attains~\eqref{eq:reduction}.
\end{proof}

\subsection{Iteration to arbitrary mean degree}\label{subsec:iteration}

Because the block count $J$ in Lemma~\ref{lem:reduction} does not depend on $L$, we can iterate the compression a fixed number of times to obtain near-tight open-neighborhood labelings for blocks of arbitrarily large mean degree.

\begin{proposition}\label{prop:prefix}
For every $0 < \eta < 1/4$ there exists an integer $N_1 \Ge 1$ such that, for every integer $b \Ge 1$, the Cartesian product of any $N_1$ graphs satisfying \eqref{eq:block} admits a labeling $\psi$ with $L_\psi$ labels satisfying
\begin{equation}\label{eq:prefix}
  u(\psi) \Ge (1 - 2\eta) N_1 b, \qquad
  L_\psi \Le (1 + \eta) N_1 b.
\end{equation}
\end{proposition}

\begin{proof}
Choose $Q \Ge 8/\eta$ to be a power of two, set $a := 1 - 2\eta$ and $\sigma := \eta / T$, and apply Lemma~\ref{lem:reduction} with $\beta := \eta$ to obtain $J, J', \alpha$. Consider the following property for positive integers $(n, \ell)$: for every integer $b \Ge 1$ and every product of $n$ graphs satisfying \eqref{eq:block}, there exists a label pair $(P, \chi)$ in $F \times [\ell b]$ with
\begin{equation}\label{eq:induction}
  u_*(P, \chi) \Ge (a n + \sigma T \ell) b.
\end{equation}
This holds at $(n, \ell) = (1, 1)$ by Lemma~\ref{lem:start}, because $a + \sigma T = 1 - \eta$ and $5/Q < \eta$.

Suppose \eqref{eq:induction} holds at $(n, \ell)$ with $T\ell > n$, and put $\tau := a n / (T\ell) + \sigma$. Then
\begin{equation*}
  0 < \tau \Le a + \sigma \Le 1 - \eta.
\end{equation*}
Partitioning $Jn$ graphs into $J$ groups of $n$ and applying Lemma~\ref{lem:reduction} with $L = \ell b$ gives a label pair in $F \times [J' \ell b]$ whose $u_*$-count is at least
\begin{equation*}
  (\tau - \sigma\alpha) J T \ell b
  = \bigl(a J n + \sigma T (1 - \alpha) J \ell\bigr) b
  \Ge (a J n + \sigma T J' \ell) b,
\end{equation*}
so \eqref{eq:induction} holds at $(Jn, J'\ell)$. Each step multiplies $T\ell / n$ by $J'/J \Le 1 - \alpha$, so after finitely many steps we reach $T\ell \Le n$ with a final block count $N_1 := n$ independent of $b$. Taking $\psi := (P, \chi)$ gives $u(\psi) \Ge a N_1 b$ by \eqref{eq:capacity} and \eqref{eq:induction}, with label count
\begin{equation*}
  L_\psi = Q \ell b = \Bigl(1 + \frac{1}{T}\Bigr) T \ell b \Le (1 + \eta) N_1 b,
\end{equation*}
proving \eqref{eq:prefix}.
\end{proof}

\section{Bounded-degree products and covering codes}\label{sec:products}

Proposition~\ref{prop:prefix} constructs open-neighborhood labelings on products of blocks satisfying a uniform degree-scale condition. To convert such labelings into dominating sets of an arbitrary bounded-degree Cartesian product, we group the factors into admissible blocks and repair uncovered prefixes collectively on reserved suffix coordinates (Figure~\ref{fig:prefix-repair}), establishing Theorem~\ref{thm:products} and Corollaries~\ref{cor:powers}--\ref{cor:connected}.

\begin{figure}[!htb]
\centering
\includegraphics[width=0.94\textwidth]{figures/fig2_prefix_repair.pdf}
\caption{Factor decomposition $A \square B = P \square A' \square B$ and fiberwise covering for a uniform label $c \in [L_\psi]$ in Lemma~\ref{lem:repair} and Proposition~\ref{prop:partial}: covered prefixes are dominated by one move in $P$, while missed prefixes receive a recursive cover $Z$ of $V(A') \times S$ on each fiber. The displayed cost bounds apply in the inductive branch $\theta\bigl(1 + \bar{d}(A)\bigr) > N_1 D$ of Proposition~\ref{prop:partial} under~\eqref{eq:small}.}
\label{fig:prefix-repair}
\end{figure}

\subsection{Covering prescribed sets of suffixes}\label{subsec:repair}

Recall from \eqref{eq:norm-frac} the dominating fraction $g(H) = \gamma(H)/\card{V(H)}$ and density $\cD(H) = \bigl(1 + \bar{d}(H)\bigr) g(H)$. In a product $A \square B$ we often need to cover only those words whose suffix lies in a prescribed subset $S \subseteq V(B)$. Write $\pi_B(S) := \card{S} / \card{V(B)}$, and let $g(B; S)$ be the minimum of $\pi_B(Z)$ over sets $Z \subseteq V(B)$ whose closed neighborhoods cover $S$, with centers allowed outside $S$. Set
\begin{equation}\label{eq:partial}
  g(A, B; S) := g(A \square B; V(A) \times S) \Le g(B; S),
\end{equation}
where the inequality follows by placing an optimal cover of $S$ at every vertex of $A$.

\begin{lemma}\label{lem:repair}
If $P$ admits a labeling $\psi$ with $L_\psi$ labels, then for graphs $A', B$ and any subset~$S \subseteq V(B)$,
\begin{equation}\label{eq:repair}
  g(P \square A', B; S)
  \Le \frac{\pi_B(S)}{L_\psi} + \frac{e(\psi)}{L_\psi}\, g(A', B; S).
\end{equation}
\end{lemma}

\begin{proof}
Let $Z \subseteq V(A' \square B)$ be a minimum cover of $V(A') \times S$. For each label $c$, take the union of the two sets
\begin{equation*}
  \{x \in V(P) : \psi(x) = c\} \times V(A') \times S \qquad \text{and} \qquad
  \{x \in V(P) : c \notin U_\psi(x)\} \times Z.
\end{equation*}
Every word with last entry in $S$ whose first entry $x$ has a neighbor labeled $c$ reaches the first set by one move in $P$; every remaining target word is covered by the copy of $Z$ at $x$. As $c$ ranges over the $L_\psi$ labels, the first sets partition $V(P) \times V(A') \times S$, while the second sets count each copy of $Z$ at $x$ once per label missing from $U_\psi(x)$. Averaging the sum of their cardinalities yields \eqref{eq:repair} by \eqref{eq:seen}.
\end{proof}

Keep track of the factor list defining each product $A$. For any graph $G$, write $d_G$ for the degree of a uniform random vertex in $G$, abbreviate $d_{G_i}$ to $d_i$, and write $I$ for the index set of the factors of $A$; define
\begin{equation}\label{eq:moments}
  E_2(A) := \sum_{i \in I} \E[d_i^2].
\end{equation}
By independence of the uniform coordinates,
\begin{equation}\label{eq:degree-square}
  \E[d_A^2] = \bar{d}(A)^2 + \sum_{i \in I} \bigl(\E[d_i^2] - \bar{d}(G_i)^2\bigr) \Le \bar{d}(A)^2 + E_2(A),
\end{equation}
where $\E[d_i^2] \Ge \bar{d}(G_i)^2$ and $\E[d_i^2] \Ge \bar{d}(G_i)$ hold by nonnegativity of variance and integrality of degrees.

Suppose a real parameter $D \Ge 1$ satisfies
\begin{equation}\label{eq:group-hyp}
  \bar{d}(G_i) \Le D \quad (i \in I), \qquad
  E_2(H') \Le D \bar{d}(H') \quad \text{for every subproduct $H'$ of $A$ with $\bar{d}(H') \Ge D$},
\end{equation}
where a subproduct uses a sublist of the given factors. Two sufficient conditions are a common factor maximum degree bound $D$, for which $d_i^2 \Le D d_i$, and the global second-moment bound $E_2(A) \Le D^2$, which gives $\bar{d}(G_i)^2 \Le \E[d_i^2] \Le D^2$ and $E_2(H') \Le D^2$, so that $E_2(H') \Le D\bar{d}(H')$ whenever $\bar{d}(H') \Ge D$. Moreover, if an integer $b \Ge D$ and a subproduct $H'$ satisfy $b \Le \bar{d}(H') \Le b + D$, then $\bar{d}(H') \Le 2b$ and \eqref{eq:degree-square} gives
\begin{equation*}
  \E[d_{H'}^2] \Le 4b^2 + 2Db \Le 6b^2,
\end{equation*}
showing that $H'$ satisfies \eqref{eq:block}.

\begin{proposition}\label{prop:partial}
For each $\eps > 0$ and each integer $k \Ge 1$ there exists a constant $C_{\eps, k} > 0$ such that, for every product $A$ and real $D \Ge 1$ satisfying \eqref{eq:group-hyp}, every graph $B$, and every $S \subseteq V(B)$,
\begin{equation}\label{eq:demand}
  g(A, B; S)
  \Le \frac{1 + \eps}{1 + \bar{d}(A)} \pi_B(S) + C_{\eps, k} \biggl(\frac{D}{1 + \bar{d}(A)}\biggr)^k g(B; S).
\end{equation}
\end{proposition}

\begin{proof}
Choose $0 < \theta < 1/8$ and then $0 < \eta \Le \theta / 2$ small enough that
\begin{equation}\label{eq:small}
  (1 + \eps / 2)(1 - 4\theta) \Ge 1, \qquad
  6\eta (1 + \eps) \Le \eps\theta / 2, \qquad
  6\eta \Le \theta^k.
\end{equation}
Let $N_1 \Ge 1$ be given by Proposition~\ref{prop:prefix} for $\eta$, set $C_{\eps, k} := (N_1 / \theta)^k$, and induct on the number of factors of $A$. If $\theta\bigl(1 + \bar{d}(A)\bigr) \Le N_1 D$, the coefficient of $g(B; S)$ in \eqref{eq:demand} is at least $1$, so \eqref{eq:partial} holds (also for $A$ empty).

Assume $\theta\bigl(1 + \bar{d}(A)\bigr) > N_1 D$, and put $b := \bigl\lfloor (1 - 2\theta)\bigl(1 + \bar{d}(A)\bigr) / N_1 \bigr\rfloor$. Since $\bigl(1 + \bar{d}(A)\bigr) / N_1 > D / \theta$, $D \Ge 1$, and $\theta < 1/8$, we have $b \Ge D$. Using $N_1 \Le N_1 D$ and $N_1 D < \theta\bigl(1 + \bar{d}(A)\bigr)$ gives
\begin{equation*}
  (1 - 3\theta)\bigl(1 + \bar{d}(A)\bigr) \Le N_1 b, \qquad
  N_1 (b + D) \Le (1 - \theta)\bigl(1 + \bar{d}(A)\bigr) \Le \bar{d}(A).
\end{equation*}
Group successive factors of $A$, closing each group as soon as its mean degree reaches $b$. Each group has mean degree in $[b, b + D]$, so at least $N_1$ groups can be formed. Stop after forming $N_1$ groups and let $P$ be their product; $P$ admits a labeling $\psi$ from Proposition~\ref{prop:prefix} because each group satisfies \eqref{eq:block}. The remaining factors form a shorter product $A'$ inheriting \eqref{eq:group-hyp} with $1 + \bar{d}(A') \Ge \theta\bigl(1 + \bar{d}(A)\bigr)$.

By \eqref{eq:prefix}, we have $e(\psi) \Le 3\eta N_1 b$ and
\begin{equation*}
  L_\psi \Ge u(\psi) \Ge (1 - 2\eta) N_1 b \Ge (1 - 4\theta)\bigl(1 + \bar{d}(A)\bigr), \qquad
  \frac{e(\psi)}{L_\psi} \Le \frac{3\eta}{1 - 2\eta} \Le 6\eta.
\end{equation*}
Applying Lemma~\ref{lem:repair} and the induction hypothesis on $A'$ yields
\begin{equation*}
  g(A, B; S)
  \Le \biggl(\frac{1 + \eps / 2}{1 + \bar{d}(A)} + \frac{6\eta (1 + \eps)}{\theta\bigl(1 + \bar{d}(A)\bigr)}\biggr) \pi_B(S)
      + \frac{6\eta}{\theta^k} C_{\eps, k} \biggl(\frac{D}{1 + \bar{d}(A)}\biggr)^k g(B; S).
\end{equation*}
The inequalities in \eqref{eq:small} complete the induction.
\end{proof}

\subsection{Bounded-degree products, covering codes, and connected domination}\label{subsec:bounded-proofs}

We use the following dual counting lower bound repeatedly throughout the rest of the paper. If a nonnegative weight function $w$ on $V(H)$ satisfies
\begin{equation}\label{eq:dual}
  \sum_{x \in N_H[y]} w(x) \Le 1 \quad \text{for all } y \in V(H),
  \qquad \text{then} \qquad
  g(H) \Ge \E_x[w(x)],
\end{equation}
since summing $\sum_{x \in N_H[y]} w(x)$ over the centers $y$ of any dominating set covers every vertex at least once.

\begin{proposition}\label{prop:finite-cap}
If every factor of $H$ has maximum degree at most $\Delta \Ge 1$, then for every $\eps > 0$ and every~integer~$k \Ge 1$, with $C_{\eps, k}$ as in Proposition~\ref{prop:partial},
\begin{equation}\label{eq:finite-cap}
  \frac{1 + \bar{d}(H)}{1 + \bar{d}(H) + \Delta} \Le \cD(H)
  \Le 1 + \eps + C_{\eps, k} \bigl(1 + \bar{d}(H)\bigr) \biggl(\frac{\Delta}{1 + \bar{d}(H)}\biggr)^k.
\end{equation}
\end{proposition}

\begin{proof}
Moving along an edge changes only one factor degree, by at most $\Delta$. Hence for $\mathbf{x} \in N_H[\mathbf{y}]$,
\begin{equation*}
  w(\mathbf{x}) := \frac{1}{1 + d_H(\mathbf{x}) + \Delta} \Le \frac{1}{1 + d_H(\mathbf{y})},
\end{equation*}
so \eqref{eq:dual} holds, and Jensen's inequality gives $\E[w] \Ge 1 / \bigl(1 + \bar{d}(H) + \Delta\bigr)$. For the upper bound, apply Proposition~\ref{prop:partial} with $A = H$, $D = \Delta$, and $B$ the one-vertex graph with $S = V(B)$, for which $g(B; S) = \pi_B(S) = 1$. Multiplying both bounds by $1 + \bar{d}(H)$ and recalling \eqref{eq:density} yields \eqref{eq:finite-cap}.
\end{proof}

\begin{theorem}\label{thm:products}
For each fixed $\Delta \Ge 1$ and every $\eps > 0$ there exists $d_0 > 0$ such that, for every Cartesian product $H = G_1 \square \cdots \square G_n$ with $\bar{d}(H) \Ge d_0$ in which each factor has maximum degree at most $\Delta$,
\begin{equation}\label{eq:thm-products}
  \card{\cD(H) - 1} < \eps.
\end{equation}
\end{theorem}

\begin{proof}
Apply Proposition~\ref{prop:finite-cap} with $k = 2$ and $\eps / 2$ in place of $\eps$. For fixed $\Delta \Ge 1$, as $\bar{d}(H) \to \infty$ we have $\bigl(1 + \bar{d}(H)\bigr) / \bigl(1 + \bar{d}(H) + \Delta\bigr) \to 1$ and $C_{\eps/2, 2} \Delta^2 / \bigl(1 + \bar{d}(H)\bigr) \to 0$ uniformly in the number and orders of the factors, so choosing $d_0$ sufficiently large gives~\eqref{eq:thm-products}.
\end{proof}

Theorem~\ref{thm:products} imposes no upper bound on the factor orders and allows disconnected factors and isolated vertices, even in a proportion tending to one. We now specialize to fixed base graphs and products of paths.

\begin{corollary}\label{cor:powers}
(a) For every fixed graph $G$,
\begin{equation}\label{eq:adcp}
  \cD(G^{\square n}) = \frac{(1 + n\bar{d}(G))\gamma(G^{\square n})}{\card{V(G)}^n} \longrightarrow 1 \qquad (n \to \infty),
\end{equation}
and if $\card{E(G)} > 0$, then
\begin{equation}\label{eq:leading}
  \gamma(G^{\square n}) \sim \frac{\card{V(G)}^{n+1}}{2n\card{E(G)}} \qquad (n \to \infty).
\end{equation}
(b) Uniformly over all paths $P_{m_1}, \dots, P_{m_n}$ of orders $m_1, \dots, m_n \Ge 2$ as $n \to \infty$,
\begin{equation}\label{eq:grid}
  \gamma(P_{m_1} \square \cdots \square P_{m_n})
  \sim \frac{\prod_{i=1}^n m_i}{1 + 2\sum_{i=1}^n (1 - 1/m_i)}.
\end{equation}
\end{corollary}

\begin{proof}
For part (a), if $G$ is edgeless then $\gamma(G^{\square n}) = \card{V(G)}^n$ and $\cD(G^{\square n}) = 1$ for all $n$. Otherwise \mbox{$\bar{d}(G) = 2\card{E(G)}/\card{V(G)} > 0$}, so $n\bar{d}(G) \to \infty$ at fixed maximum degree; Theorem~\ref{thm:products} gives \eqref{eq:adcp}, and hence \eqref{eq:leading} since $1 + n\bar{d}(G) \sim n\bar{d}(G)$. For part (b), each $P_{m_i}$ ($m_i \Ge 2$) has maximum degree at most $2$ and mean degree $2(1 - 1/m_i) \Ge 1$, so the product has mean degree at least $n \to \infty$; Theorem~\ref{thm:products} ($\Delta = 2$) gives~\eqref{eq:grid}.
\end{proof}

Retaining a largest complete factor as the suffix graph $B$ in Proposition~\ref{prop:partial} removes the fixed degree cap for Hamming graphs and settles radius-one covering codes uniformly across all alphabets.

\begin{corollary}\label{cor:codes}
(a) For every $\eps > 0$ there exists $n_0 \Ge 1$ such that, for all $n \Ge n_0$ and all integers $q \Ge 2$,
\begin{equation}\label{eq:codes-uniform}
  1 \Le \frac{(1 + n(q - 1)) K_q(n, 1)}{q^n} < 1 + \eps.
\end{equation}
In particular, $\lim_{n\to\infty} \cD(K_q^{\square n}) = 1$ for every fixed $q \Ge 2$, including non-prime powers ($q = 6, 10, 12$).

\noindent
(b) Let $H = K_{q_1} \square \cdots \square K_{q_n}$ be a product of complete graphs ($q_i \Ge 1$) and set \mbox{$D := \max_{1 \Le i \Le n} (q_i - 1)$}, with $D := 0$ for the empty product. Along any sequence with $D / \bigl(1 + \bar{d}(H)\bigr) \to 0$,
\begin{equation}\label{eq:hamming}
  \cD(H) \longrightarrow 1.
\end{equation}
\end{corollary}

\begin{proof}
We prove part (b) first and deduce part (a). Every product $H = K_{q_1} \square \cdots \square K_{q_n}$ is regular, so counting balls gives $\cD(H) \Ge 1$, with equality if $D = 0$. When $D \Ge 1$, reserve one complete factor of order $1 + D$ as $B$ and let $A$ be the product of the remaining factors. Then $1 + \bar{d}(A) = 1 + \bar{d}(H) - D$, factors of $A$ have maximum degree at most $D$, and $g(B) = 1 / (1 + D)$. Proposition~\ref{prop:partial} with $S = V(B)$, $k = 2$, and $\eps > 0$ gives
\begin{equation*}
  \cD(H) \Le \frac{1 + \bar{d}(H)}{1 + \bar{d}(A)} \biggl(1 + \eps + C_{\eps, 2} \frac{D}{1 + \bar{d}(A)} \cdot \frac{D}{1 + D}\biggr).
\end{equation*}
Since $\bigl(1 + \bar{d}(A)\bigr) / \bigl(1 + \bar{d}(H)\bigr) = 1 - D / \bigl(1 + \bar{d}(H)\bigr)$ and $D / (1 + D) < 1$, the right-hand side is bounded by a function of $D / \bigl(1 + \bar{d}(H)\bigr)$ and $\eps$ alone that tends to $1 + \eps$ as $D / \bigl(1 + \bar{d}(H)\bigr) \to 0$, proving \eqref{eq:hamming}. For equal alphabets $q_1 = \cdots = q_n = q \Ge 2$,
\begin{equation*}
  \frac{D}{1 + \bar{d}(H)} = \frac{q - 1}{1 + n(q - 1)} < \frac{1}{n},
\end{equation*}
independently of $q$; since $K_q(n, 1) = \gamma(K_q^{\square n})$, the preceding estimate (with $\eps / 2$ in place of $\eps$) gives~\eqref{eq:codes-uniform}.
\end{proof}

For connected bounded-degree products, reserving a small connecting layer shows that requiring connectivity incurs no asymptotic overhead.

\begin{corollary}\label{cor:connected}
For Cartesian products $H$ of connected factors of maximum degree at most a fixed $\Delta \Ge 1$, uniformly as $\bar{d}(H) \to \infty$,
\begin{equation*}
  \frac{(1 + \bar{d}(H))\gamma_c(H)}{\card{V(H)}} \longrightarrow 1.
\end{equation*}
In particular, $\gamma_c(G^{\square n}) \sim \gamma(G^{\square n})$ as $n \to \infty$ for every fixed connected graph $G$.
\end{corollary}

\begin{proof}
A Cartesian product of connected graphs is connected. Using the connecting-layer construction of \citet{Griggs21}, for any connected graphs $A$ and $B$, let $Z$ be a minimum dominating set of $A$ and fix $b \in V(B)$. The set $(Z \times V(B)) \cup (V(A) \times \{b\})$ dominates $A \square B$ and induces a connected subgraph because every copy $\{z\} \times V(B)$ meets the connected layer $V(A) \times \{b\}$, giving
\begin{equation*}
  \frac{\gamma_c(A \square B)}{\card{V(A \square B)}} \Le g(A) + \frac{1}{\card{V(B)}}.
\end{equation*}
Given connected factors of maximum degree at most $\Delta \Ge 1$, for sufficiently large $\bar{d}(H)$ form two disjoint groups of factors, closing each as soon as its total mean degree reaches $\bar{d}(H)^{2/3}$; each group has mean degree in $[\bar{d}(H)^{2/3}, \bar{d}(H)^{2/3} + \Delta]$ and therefore order at least $1 + \bar{d}(H)^{2/3}$. Letting $B$ be the product of both groups leaves a remaining product $A$ with $\card{V(B)} \Ge (1 + \bar{d}(H)^{2/3})^2$ and $\bar{d}(A) \Ge \bar{d}(H) - 2(\bar{d}(H)^{2/3} + \Delta)$, so $1 + \bar{d}(A) \sim 1 + \bar{d}(H)$. Applying the preceding bound and Theorem~\ref{thm:products} gives, uniformly as $\bar{d}(H) \to \infty$,
\begin{equation*}
  \cD(H)
  \Le \frac{(1 + \bar{d}(H)) \gamma_c(H)}{\card{V(H)}}
  \Le \frac{1 + \bar{d}(H)}{1 + \bar{d}(A)} \cD(A) + \frac{1 + \bar{d}(H)}{(1 + \bar{d}(H)^{2/3})^2} \longrightarrow 1.
\end{equation*}
For powers of a fixed connected graph $G$, dividing the asymptotic estimates for $\gamma_c(G^{\square n})$ and $\gamma(G^{\square n})$ yields $\gamma_c(G^{\square n}) \sim \gamma(G^{\square n})$, with equality $1 = 1$ when $\card{V(G)} = 1$.
\end{proof}

\section{Extremal densities under moment budgets}\label{sec:extrema}

Theorem~\ref{thm:products} shows that uniformly bounded factor degrees force $\cD(H) \to 1$ as $\bar{d}(H) \to \infty$. When factor degrees are allowed to grow with $\bar{d}(H)$, two competing effects appear: isolated vertices can inflate $\cD(H)$ above $1$, while sparse high-degree letters can push $\cD(H)$ below $1$. We quantify both effects through the second-moment sum $E_2(H)$ of \eqref{eq:moments}, combining the prefix--suffix estimate of Proposition~\ref{prop:partial} with random vertex marking and dual weight functions.

For a positive rational $\mu$ and a real $R \Ge 1$, let $\cM(\mu, R)$ consist of all finite lists of graphs $H = G_1 \square \cdots \square G_n$ with average degree $\bar{d}(H) = \mu$ satisfying the second-moment budget
\begin{equation}\label{eq:budget}
  E_2(H) \Le R\mu.
\end{equation}
For an integer $D \Ge 1$, let $\cC(\mu, D)$ consist of the lists with average degree $\mu$ in which every factor has maximum degree at most $D$, so that $\cC(\mu, D) \subseteq \cM(\mu, D)$.

Both classes are nonempty for every positive rational $\mu$, integer $D \Ge 1$, and real $R \Ge 1$. Indeed, every rational $a \Ge 0$ is realized as the average degree of a list of maximum factor degree at most $1$: take $\lfloor a \rfloor$ single edges $K_2$ together with one factor in which a fraction $a - \lfloor a \rfloor$ of the vertices are paired in disjoint edges and the rest are isolated, using order twice a denominator of $a - \lfloor a \rfloor$. Since all degrees lie in $\{0, 1\}$, we also have $E_2 = a$, letting us raise any average degree to a larger rational target without changing $E_2(H) - \bar{d}(H)$.

Define the envelope functions
\begin{equation}\label{eq:curves}
  \varphi(\mu, R) := 1 + (1 + \mu) e^{-\mu / R}, \qquad
  f(s) :=
    \begin{cases}
      1 - s/4, & 0 \Le s \Le 2, \\
      1/s, & s > 2.
    \end{cases}
\end{equation}

\begin{theorem}\label{thm:extrema}
As $\mu \to \infty$ through positive rationals,
\begin{equation*}
  \sup_{H \in \cC(\mu, D)} \cD(H) \sim \varphi(\mu, D), \qquad
  \sup_{H \in \cM(\mu, R)} \cD(H) \sim \varphi(\mu, R), \qquad
  \inf_{H \in \cM(\mu, R)} \cD(H) \sim f(R - 1).
\end{equation*}
The first estimate is uniform over all integers $D \Ge 1$, and the other two are uniform over all reals $R \Ge 1$.
\end{theorem}

The relative errors in Theorem~\ref{thm:extrema} vanish even when $\varphi(\mu, R)$ diverges or $f(R - 1)$ tends to zero (Figure~\ref{fig:extrema}).

\begin{figure}[!htb]
\centering
\includegraphics[width=0.94\textwidth]{figures/fig3_extrema.pdf}
\caption{Extremal density envelopes of Theorem~\ref{thm:extrema}: (a) piecewise lower envelope $f(R - 1)$ over $\cM(\mu, R)$ with transition at $R = 3$ ($s = 2$); (b) upper envelope $\varphi(\mu, R) = 1 + e^{-\tau}$ plotted against $\tau := \mu / R - \log(1 + \mu)$.}
\label{fig:extrema}
\end{figure}

\subsection{Marking vertices and Laplace transform}\label{subsec:marking}

For any graph $B$ and $0 \Le p \Le 1$, define
\begin{equation}\label{eq:transform}
  L_B(p) := \E[e^{-p d_B}].
\end{equation}
By independence of the coordinates in a Cartesian product, $L_{A \square B}(p) = L_A(p) L_B(p)$.

\begin{lemma}\label{lem:laplace}
Under the second-moment budget \eqref{eq:budget} with $\bar{d}(H) = \mu$, for every $0 \Le p \Le 1$,
\begin{equation}\label{eq:laplace}
  L_H(p) \Le \exp\biggl(-\frac{\mu}{R} (1 - e^{-pR})\biggr).
\end{equation}
\end{lemma}

\begin{proof}
For every $v \Ge 0$, applying $e^z \Ge 1 + z$ with $z = v(R - d_i)$ and summing over the factors gives
\begin{equation*}
  \sum_{i=1}^n \E\bigl[d_i e^{-v d_i}\bigr]
  \Ge e^{-vR} \bigl(\mu + v(R\mu - E_2(H))\bigr)
  \Ge e^{-vR} \mu.
\end{equation*}
Integrating over $0 \Le v \Le p$ yields
\begin{equation*}
  \sum_{i=1}^n \bigl(1 - \E[e^{-p d_i}]\bigr) \Ge \frac{\mu}{R} (1 - e^{-pR}).
\end{equation*}
By independence,
\begin{equation*}
  L_H(p) = \prod_{i=1}^n \E[e^{-p d_i}],
\end{equation*}
and applying $x \Le e^{x - 1}$ to each factor proves \eqref{eq:laplace}.
\end{proof}

Mark each vertex of a graph $B$ independently with probability $p$, and let $S \subseteq V(B)$ be the union of the closed neighborhoods of the marked vertices. A vertex $y \in V(B)$ is missed with probability \mbox{$(1 - p)^{1 + d_B(y)} \Le (1 - p) e^{-p d_B(y)}$}. Consequently,
\begin{equation}\label{eq:mark}
  \E[g(B; S)] \Le p, \qquad
  \E\bigl[\pi_B(V(B) \setminus S)\bigr] \Le (1 - p) L_B(p), \qquad
  g(B) \Le p + (1 - p) L_B(p),
\end{equation}
where the last inequality follows by adding all missed vertices to the marked set.

\begin{lemma}\label{lem:marked}
Let $H = A \square B$, where $A$ and $D \Ge 1$ satisfy \eqref{eq:group-hyp}. For all $\eps > 0$, integers $k \Ge 1$, and $0 \Le p \Le 1$, with $C_{\eps, k}$ as in Proposition~\ref{prop:partial},
\begin{equation}\label{eq:marked}
  g(H) \Le \frac{1 + \eps}{1 + \bar{d}(A)} + C_{\eps, k} \biggl(\frac{D}{1 + \bar{d}(A)}\biggr)^k p + p(1 - p) L_B(p) + (1 - p)^2 L_H(p).
\end{equation}
\end{lemma}

\begin{proof}
Take the random set $S \subseteq V(B)$ generated by independent marking at probability $p$. Cover $V(A) \times S$ using Proposition~\ref{prop:partial} together with $\pi_B(S) \Le 1$, and at every suffix outside $S$ place a minimum dominating set of $A$ in its copy, at relative cost at most $p + (1 - p) L_A(p)$ by \eqref{eq:mark}. Taking expectations, applying the first two bounds of \eqref{eq:mark}, and using $L_A(p) L_B(p) = L_H(p)$ yields \eqref{eq:marked}.
\end{proof}

\subsection{Upper bound on the supremum}\label{subsec:upper}

Under \eqref{eq:budget} with $\bar{d}(H) = \mu$, define the auxiliary scales
\begin{equation}\label{eq:scales}
  K := \frac{1 + \mu}{R}, \qquad
  D_* := \sqrt{R(1 + \mu)}, \qquad
  p := \min\biggl(1, \frac{K}{R}\biggr).
\end{equation}
Every subproduct $A$ of $H$ satisfies $E_2(A) \Le R\mu \Le D_*^2$ and therefore obeys \eqref{eq:group-hyp} with parameter $D_*$.

\begin{lemma}\label{lem:suffix}
Under \eqref{eq:budget} and $0 < \theta < 1$, for any factor split $H = A \square B$ with $\bar{d}(B) \Ge \theta(1 + \mu)$ and $K \Ge \theta \log 2$,
\begin{align}
  (1 + \mu) p \biggl(\frac{D_*}{1 + \mu}\biggr)^6 &\Le K^{-1}, \label{eq:power-error} \\
  (1 + \mu) p(1 - p) L_B(p) &\Le K^2 e^{-\theta^2 K / 2}, \label{eq:suffix-error} \\
  (1 + \mu) (1 - p)^2 L_H(p) &\Le (1 + \mu) e^{-\mu / R} \exp(K e^{-K}). \label{eq:both-error}
\end{align}
\end{lemma}

\begin{proof}
From \eqref{eq:scales} we have $(1 + \mu) p \Le K^2$ and $D_* / (1 + \mu) = K^{-1/2}$, giving \eqref{eq:power-error}. If $p = 1$, then $1 - p = 0$ and \eqref{eq:suffix-error}--\eqref{eq:both-error} are immediate. Otherwise $p R = K$. Since $E_2(B) \Le R(1 + \mu)$ and $\bar{d}(B) \Ge \theta(1 + \mu)$, we have \mbox{$E_2(B) \Le (R / \theta) \bar{d}(B)$}, so Lemma~\ref{lem:laplace} applied to $B$ with $R/\theta$ in place of $R$ gives
\begin{equation*}
  (1 - p) L_B(p) \Le L_B(p) \Le \exp\bigl(-\theta^2 K (1 - e^{-K/\theta})\bigr),
\end{equation*}
and $1 - e^{-K/\theta} \Ge 1/2$ since $K \Ge \theta \log 2$, proving \eqref{eq:suffix-error}. Finally, $(1 - p)^2 L_H(p) \Le L_H(p)$, so Lemma~\ref{lem:laplace} and $\mu / R \Le K$ yield \eqref{eq:both-error}.
\end{proof}

\begin{proposition}\label{prop:upper}
Uniformly under \eqref{eq:budget} as $\mu \to \infty$,
\begin{equation*}
  \cD(H) \Le (1 + o(1)) \varphi(\mu, R).
\end{equation*}
\end{proposition}

\begin{proof}
Passing to subsequences, we may assume either $K \to \infty$ or $K = O(1)$.

Suppose first that $K \to \infty$, and fix $0 < \theta < 1/8$. Each factor has mean degree at most $D_* = o(1 + \mu)$. Group successive factors into $A$ until $\bar{d}(A)$ first reaches $(1 - 2\theta)(1 + \mu)$, leaving an excess of at most $D_*$. The remaining product $B$ has $\bar{d}(B) \Ge 2\theta(1 + \mu) - 1 - D_*$, hence $\bar{d}(B) \Ge \theta(1 + \mu)$ for large $\mu$. Applying Lemma~\ref{lem:marked} with $D_*$ for $D$, $k = 6$, $\eps = \theta$, and \eqref{eq:scales}, multiplying by $1 + \mu$, and using \eqref{eq:power-error}--\eqref{eq:both-error} of Lemma~\ref{lem:suffix} gives
\begin{equation*}
  \cD(H) \Le \frac{1 + \theta}{1 - 2\theta} + O_\theta(K^{-1}) + K^2 e^{-\theta^2 K / 2} + (1 + \mu) e^{-\mu / R} \exp(K e^{-K}).
\end{equation*}
Dividing by $\varphi(\mu, R)$ gives upper limit at most $(1 + \theta)/(1 - 2\theta)$, and letting $\theta \downarrow 0$ yields the~bound.

Suppose instead that $K$ stays bounded. Then $R \to \infty$ and $e^{-\mu / R}$ is bounded away from zero. Applying the third inequality of \eqref{eq:mark} directly to $H$ with probability $R^{-1/2}$ and invoking Lemma~\ref{lem:laplace} gives
\begin{equation*}
  g(H) \Le R^{-1/2} + e^{-\mu / R} \exp\biggl(\frac{\mu}{R} e^{-\sqrt{R}}\biggr)
  = (1 + o(1)) e^{-\mu / R},
\end{equation*}
which implies $\cD(H) \Le (1 + o(1))(1 + \mu) e^{-\mu / R}$, and hence $\cD(H) \Le (1 + o(1)) \varphi(\mu, R)$.
\end{proof}

\subsection{Typical words and lower bound on the infimum}\label{subsec:lower}

Write $d_i(v)$ for the degree of a vertex $v \in V(G_i)$. For any product $H = G_1 \square \cdots \square G_n$ and $h > 0$, call a word $\mathbf{x} = (x_1, \dots, x_n) \in V(H)$ typical if
\begin{equation}\label{eq:typical}
  d_H(\mathbf{x}) \Le \bar{d}(H) + h \qquad \text{and} \qquad d_i(x_i) \Le h \quad \text{for all } 1 \Le i \Le n.
\end{equation}

\begin{lemma}\label{lem:typical}
The fraction of atypical words in $V(H)$ is at most $2 E_2(H) / h^2$. A center whose letter degrees are all at most $h$ and that covers a typical word has closed neighborhood of size at most $1 + \bar{d}(H) + 2h$. A center possessing a letter of degree greater than $h$ can cover typical words only by changing that unique letter.
\end{lemma}

\begin{proof}
By \eqref{eq:degree-square}, $\mathrm{Var}(d_H) \Le E_2(H)$, so Chebyshev's inequality bounds the probability of violating $d_H(\mathbf{x}) \Le \bar{d}(H) + h$ by $E_2(H) / h^2$, while Markov's inequality and a union bound give
\begin{equation*}
  \Prob\bigl(\exists\, i \in \{1, \dots, n\} : d_i(x_i) > h\bigr)
  \Le \sum_{i=1}^n \frac{\E[d_i^2]}{h^2} = \frac{E_2(H)}{h^2}.
\end{equation*}
A center differs from any covered word in at most one coordinate; if all its letter degrees are at most $h$, its total degree exceeds that of the covered typical word by at most $h$, giving closed neighborhood size at most $1 + \bar{d}(H) + 2h$. Any letter of degree exceeding $h$ must be changed to reach a typical word, so a center with two such letters covers no typical word.
\end{proof}

Define the neighbor excess degree at a word $\mathbf{x} \in V(H)$ by
\begin{equation}\label{eq:excess}
  b_H(\mathbf{x}) := \sum_{i=1}^n \sum_{v \sim_{G_i} x_i} \bigl(d_i(v) - 1\bigr), \qquad
  \E[b_H] = E_2(H) - \bar{d}(H).
\end{equation}
Each summand is nonnegative, and the expectation identity follows because each $v \in V(G_i)$ appears for exactly $d_i(v)$ choices of $x_i$.

\begin{proposition}\label{prop:lower}
Uniformly under \eqref{eq:budget} as $\mu \to \infty$,
\begin{equation*}
  \cD(H) \Ge (1 - o(1)) f(R - 1).
\end{equation*}
\end{proposition}

\begin{proof}
Set $s := R - 1 \Ge 0$. For any $\mathbf{y} \in N_H[\mathbf{x}]$, either $\mathbf{y} = \mathbf{x}$ (where $b_H(\mathbf{x}) \Ge 0$) or changing one coordinate removes a letter of degree at least $1$ and replaces it by a neighbor, so $d_H(\mathbf{y}) \Le d_H(\mathbf{x}) + b_H(\mathbf{x})$. Hence the weights $w(\mathbf{x}) := 1 / \bigl(1 + d_H(\mathbf{x}) + b_H(\mathbf{x})\bigr)$ satisfy \eqref{eq:dual}, and Jensen's inequality with \eqref{eq:excess} yields
\begin{equation*}
  \cD(H) \Ge \frac{1 + \mu}{1 + \mu + \E[b_H]} \Ge \frac{1 + \mu}{1 + \mu + s\mu} \Ge \frac{1}{1 + s}.
\end{equation*}
This proves the bound along any subsequence with $s \to \infty$, since $f(s) = 1/s$ for $s > 2$.

For bounded $s$, set $h := (1 + \mu)^{3/4}$ and $c := \max(2, s)$, give atypical words weight $0$, and give typical words
\begin{equation*}
  w(\mathbf{x}) := \frac{1}{1 + \mu + 2h} \max\biggl(0, \frac{2}{c} - \frac{1 + b_H(\mathbf{x})}{(1 + \mu) c^2}\biggr).
\end{equation*}
Since $c \Ge 2$ we have $w(\mathbf{x}) \Le 1/(1 + \mu + 2h)$. Moreover, expanding $\bigl(1 + b_H(\mathbf{x}) - c(1 + \mu)\bigr)^2 \Ge 0$ gives
\begin{equation*}
  \frac{2}{c} - \frac{1 + b_H(\mathbf{x})}{(1 + \mu) c^2} \Le \frac{1 + \mu}{1 + b_H(\mathbf{x})},
\end{equation*}
so $w(\mathbf{x}) \Le 1/\bigl(1 + b_H(\mathbf{x})\bigr)$. A center with all letter degrees at most $h$ covers weight at most $1$ by Lemma~\ref{lem:typical}. A center with a letter of degree $d > h$ covering a typical word has exactly one such letter and covers at most $d$ typical words, each having $b_H(\mathbf{x}) \Ge d - 1$ by \eqref{eq:excess}, so it covers weight at most $d / d = 1$.

By \eqref{eq:dual}, Lemma~\ref{lem:typical}, and \eqref{eq:excess}, dropping $\max(0, \cdot)$ and extending the subtracted term to all words gives
\begin{equation*}
  \cD(H) \Ge \frac{1 + \mu}{1 + \mu + 2h} \Biggl(\frac{2}{c}\biggl(1 - \frac{2 E_2(H)}{h^2}\biggr) - \frac{1 + s\mu}{(1 + \mu) c^2}\Biggr).
\end{equation*}
For bounded $s$, $E_2(H) = O(1 + \mu)$, so the right-hand side equals $2/c - s/c^2 + o(1) = f(s) + o(1)$ uniformly on every bounded interval of $s$, where $f(s)$ is bounded away from zero.
\end{proof}

\subsection{Extremal constructions and proofs of Theorem~\ref{thm:extrema} and Corollary~\ref{cor:thresholds}}\label{subsec:extrema-proofs}

\begin{lemma}\label{lem:cliques}
For every positive rational $\mu$ and every integer $D \Ge 1$,
\begin{equation*}
  \sup_{H \in \cC(\mu, D)} \cD(H) \Ge (1 + \mu) e^{-\mu / D} + \bigl(1 - e^{-\mu / D}\bigr)^2.
\end{equation*}
\end{lemma}

\begin{proof}
For each integer $n \Ge \mu / D$, take $n$ copies of a graph having a fraction $a := \mu / (nD)$ of its vertices in disjoint cliques of order $D + 1$ and the remaining vertices isolated (order equal to $D + 1$ times a denominator of $a$ suffices). The average degree is $\mu$, and the fraction of isolated words is $z_n := (1 - a)^n$. Since degrees are constant along every edge of the product, the weights $w(\mathbf{x}) := 1/\bigl(1 + d_H(\mathbf{x})\bigr)$ satisfy \eqref{eq:dual}. Isolated words contribute $z_n$ to $\E[w]$, while on non-isolated words Cauchy--Schwarz yields a further contribution of at least $(1 - z_n)^2 / (1 + \mu)$. Multiplying by $1 + \mu$ and letting $n \to \infty$ at fixed $\mu, D$ proves the lemma.
\end{proof}

\begin{lemma}\label{lem:stars}
Uniformly over $R \Ge 1$ as $\mu \to \infty$ through positive rationals,
\begin{equation*}
  \inf_{H \in \cM(\mu, R)} \cD(H) \Le (1 + o(1)) f(R - 1).
\end{equation*}
\end{lemma}

\begin{proof}
Write $s := R - 1 \Ge 0$ and assume $\mu > 2$. A star with $d$ leaves has mean degree $2d/(d + 1)$ and mean of $d_i(d_i - 1)$ equal to $d(d - 1)/(d + 1)$. Take one factor composed of disjoint $d$-leaf stars and isolated vertices, and supplement it with factors of maximum degree at most $1$ as at the beginning of Section~\ref{sec:extrema} to make the average degree $\mu$. Since they add $0$ to $E_2(H) - \mu$, the star factor need only contribute at most $s\mu$.

If $s \Ge 2$, take a single star with $d := \lfloor s\mu \rfloor$ leaves. Its contribution to $E_2(H) - \mu$ is at most $d \Le s\mu$, and choosing all words with the star center in this coordinate gives
\begin{equation*}
  \cD(H) \Le \frac{1 + \mu}{d + 1} \Le \frac{1 + 1/\mu}{s}.
\end{equation*}

If $0 \Le s \Le 2$, set $d := \lfloor 2\mu \rfloor$ and pick a rational $a \in [0, s/2]$ with $s/2 - a \Le 1/\mu$. Place a fraction $a$ of the vertices of the star factor in disjoint $d$-leaf stars and leave the rest isolated, using order $d + 1$ times a denominator of $a$. Its contribution to $E_2(H) - \mu$ is at most $a d \Le s\mu$. Select all words with a star center in this coordinate, and at each isolated letter place a minimum dominating set of the remaining product (whose average degree differs from $\mu$ by at most $2$). By Theorem~\ref{thm:products} with $\Delta = 1$, uniformly over $0 \Le s \Le 2$,
\begin{equation*}
  \cD(H) \Le a \frac{1 + \mu}{d + 1} + (1 - a)(1 + o(1)) = 1 - \frac{s}{4} + o(1),
\end{equation*}
and since $f(s) \Ge 1/2$ on $[0, 2]$, the relative error tends to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:extrema}]
Since $\cC(\mu, D) \subseteq \cM(\mu, D)$, Proposition~\ref{prop:upper} provides the upper bound for both suprema. For $\cC(\mu, D)$, Lemma~\ref{lem:cliques} gives a lower bound whose relative deficit from $\varphi(\mu, D) = 1 + (1 + \mu) e^{-\mu / D}$ is at most $2 e^{-\mu / D} / \bigl(1 + (1 + \mu) e^{-\mu / D}\bigr) \Le 2/(1 + \mu) \to 0$. For $\cM(\mu, R)$, set $D := \lfloor R \rfloor \Ge R/2$, so $\cC(\mu, D) \subseteq \cM(\mu, R)$. If $\mu / R \Ge 2\log(1 + \mu)$, then both values $\varphi(\mu, D)$ and $\varphi(\mu, R)$ in \eqref{eq:curves} lie in $[1, 1 + 1/(1 + \mu)]$. Otherwise,
\begin{equation*}
  0 \Le \frac{\mu}{D} - \frac{\mu}{R}
  \Le \frac{2\mu}{R^2} \Le \frac{8 (\log(1 + \mu))^2}{\mu} = o(1),
\end{equation*}
so $\varphi(\mu, D) \sim \varphi(\mu, R)$ in both regimes; Proposition~\ref{prop:lower} and Lemma~\ref{lem:stars} give the infimum.
\end{proof}

\begin{corollary}\label{cor:thresholds}
Let $\mu \to \infty$ through positive rationals, paired with integers $D \Ge 1$ in (a) and reals $R \Ge 1$ in (b). (a) On $\cC(\mu, D)$, $\cD(H) \to 1$ uniformly if and only if
\begin{equation}\label{eq:cap-limit}
  \frac{\mu}{D} - \log(1 + \mu) \longrightarrow +\infty.
\end{equation}
(b) Uniform convergence of $\cD(H)$ to $1$ over $\cM(\mu, R)$ holds if and only if $R \to 1$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:extrema}, $\sup_{H \in \cC(\mu, D)} \cD(H) \to 1$ if and only if $(1 + \mu) e^{-\mu / D} \to 0$, which is equivalent to \eqref{eq:cap-limit}. Condition \eqref{eq:cap-limit} implies $D / (1 + \mu) \to 0$, so the lower bound in Proposition~\ref{prop:finite-cap} also converges to $1$, proving part (a). For part (b), since $f(s)$ is strictly decreasing from $f(0) = 1$, Theorem~\ref{thm:extrema} shows that $\inf_{H \in \cM(\mu, R)} \cD(H) \to 1$ if and only if $R \to 1$, in which case $(1 + \mu) e^{-\mu / R} \to 0$ and the supremum also converges to $1$.
\end{proof}

\section{Factor-level criterion for asymptotic optimality}\label{sec:criterion}

Corollary~\ref{cor:thresholds} determines when $\cD(H) \to 1$ holds uniformly over all products in $\cC(\mu, D)$ or $\cM(\mu, R)$, yet individual sequences with unbounded ratio $E_2(H)/\bar{d}(H)$ can still satisfy $\cD(H) \to 1$. Under a second-moment gap excluding low-degree obstructions, the only remaining mechanism that can prevent $\cD(H)$ from converging to $1$ is a subset of high-degree letters in individual factors whose open neighborhoods cover disproportionately many words. For $S \subseteq V(G_i)$, define its open neighborhood
\begin{equation*}
  N_i(S) := \{v \in V(G_i) : v \sim_{G_i} u \text{ for some } u \in S\},
\end{equation*}
and for $r > 0$ and $\delta \Ge 0$ set
\begin{equation}\label{eq:surplus}
  a_i(r) := \max_{S \subseteq V(G_i)} \frac{\card{N_i(S)} - r\card{S}}{\card{V(G_i)}}, \qquad
  \cS_H(r) := \sum_{i=1}^n a_i(r), \qquad
  \cS_\delta(H) := \cS_H\bigl((1 + \delta)(1 + \bar{d}(H))\bigr).
\end{equation}
Each maximum exists and lies in $[0, 1]$, by taking $S = \varnothing$ and noting $\card{N_i(S)} \Le \card{V(G_i)}$. The same product scale $1 + \bar{d}(H)$ enters every summand.

\begin{theorem}\label{thm:criterion}
Consider any sequence of products $H = G_1 \square \cdots \square G_n$ with $\bar{d}(H) > 0$ and
\begin{equation}\label{eq:gap}
  \frac{\bar{d}(H)^2}{E_2(H)} - \log\bigl(1 + \bar{d}(H)\bigr) \longrightarrow +\infty.
\end{equation}
Then the following equivalence holds:
\begin{equation*}
  \cD(H) \longrightarrow 1
  \quad\Longleftrightarrow\quad
  \cS_\delta(H) \longrightarrow 0 \quad \text{for every fixed } \delta > 0.
\end{equation*}
\end{theorem}

For example, if all vertex degrees in every factor are at most $1 + \bar{d}(H)$, then $\card{N_i(S)} \Le (1 + \bar{d}(H))\card{S}$ gives $\cS_\delta(H) = 0$ for every $\delta > 0$. Theorem~\ref{thm:criterion} also permits letters of degree much larger than $1 + \bar{d}(H)$ provided their neighborhoods contribute $o(1)$ to the sum.

\subsection{Counting typical words in fibers}\label{subsec:fibers}

\begin{lemma}\label{lem:loss}
For every Cartesian product $H$ and every $\delta > 0$,
\begin{equation}\label{eq:loss}
  (1 + \delta) \cD(H) \Ge 1 - \cS_\delta(H) - \frac{8 E_2(H)}{\delta^2 (1 + \bar{d}(H))^2}.
\end{equation}
\end{lemma}

\begin{proof}
Choose a minimum dominating set of $H$, and set $h := \delta(1 + \bar{d}(H)) / 2$ in \eqref{eq:typical}, so $r := (1 + \delta)(1 + \bar{d}(H)) = 1 + \bar{d}(H) + 2h$. Call a letter large if its degree exceeds $h$. By Lemma~\ref{lem:typical}, a center with no large letter covers at most $r$ typical words, while a center with at least two large letters covers none.

Group the centers having exactly one large letter by the coordinate $i$ of that letter and by the tuple of all other letters. Within one fiber, let $S \subseteq V(G_i)$ be the set of large letters occurring at these centers. Every typical word they cover lies in this fiber with its $i$th entry in $N_i(S)$, so these centers cover at most $\card{N_i(S)} \Le r\card{S} + \card{V(G_i)} a_i(r)$ typical words by \eqref{eq:surplus}. Summing over all $\card{V(H)}/\card{V(G_i)}$ fibers and all $i$ counts each grouped center once, contributing at most $\card{V(H)}\cS_\delta(H)$ beyond $r$ per center; Lemma~\ref{lem:typical} gives
\begin{equation*}
  \card{V(H)}\biggl(1 - \frac{2 E_2(H)}{h^2}\biggr)
  \Le r \gamma(H) + \card{V(H)} \cS_\delta(H).
\end{equation*}
Dividing by $\card{V(H)}$ and substituting $r = (1 + \delta)(1 + \bar{d}(H))$ and $h = \delta(1 + \bar{d}(H)) / 2$ yields \eqref{eq:loss}.
\end{proof}

\subsection{Covering by one coordinate at a time}\label{subsec:peeling}

To prove the reverse bound, we use the sets $S_i$ attaining the maxima in \eqref{eq:surplus} to cover words at the first coordinate hitting $N_i(S_i)$, leaving a residual product on the surviving letters.

\begin{lemma}\label{lem:delete}
Suppose a graph has mean degree $d$ and degree second moment $m_2$. After deleting a fraction $p < 1$ of its vertices, the remaining induced graph contains a spanning subgraph with mean degree $d'$ and degree second moment $m'_2$ satisfying
\begin{equation*}
  d' \Ge d - 4\sqrt{p m_2}, \qquad m'_2 \Le 2 m_2.
\end{equation*}
\end{lemma}

\begin{proof}
If $p \Le 1/2$, keep the full induced subgraph. Its sum of squared degrees does not increase while its order drops by at most a factor of $2$, giving $m'_2 \Le 2 m_2$. Every deleted edge touches at least one deleted vertex, so by Cauchy--Schwarz the total degree sum falls by at most twice the sum of old degrees at deleted vertices, hence by at most $2\sqrt{p m_2}$ times the original order. If $d \Le 2\sqrt{p m_2}$, nonnegativity of $d'$ suffices; otherwise dividing by the smaller remaining order gives $d' \Ge d - 2\sqrt{p m_2}$. If $p > 1/2$, take the edgeless spanning subgraph ($d' = m'_2 = 0$); Cauchy--Schwarz gives $d \Le 4\sqrt{p m_2}$, as required.
\end{proof}

\begin{lemma}\label{lem:first-coordinate}
Given a product $A$ and reals $r, M > 0$, there exist a real number $\varrho$ and a product $A'$ satisfying
\begin{align}
  0 \Le \varrho &\Le \exp\bigl(-\min(M, \cS_A(r))\bigr), \label{eq:no-hit} \\
  E_2(A') &\Le 2 E_2(A), \qquad
  \bar{d}(A') \Ge \bar{d}(A) - 4\sqrt{(M + 1) E_2(A)}, \label{eq:retained}
\end{align}
such that for every graph $B$ and every $S \subseteq V(B)$,
\begin{equation}\label{eq:hit}
  g(A, B; S) \Le \frac{1 - \varrho}{r} + \varrho\, g(A', B; S).
\end{equation}
\end{lemma}

\begin{proof}
For each factor $G_i$ of $A$, choose a maximizing set $S_i \subseteq V(G_i)$ in \eqref{eq:surplus}, and put $U_i := N_i(S_i)$ and $p_i := \card{U_i} / \card{V(G_i)}$. Then $p_i \Ge a_i(r)$ and $r \card{S_i} / \card{V(G_i)} \Le p_i$. Reindex the factors in an arbitrary order and process them consecutively, stopping as soon as the cumulative sum of $p_i$ reaches $M$, or when all factors are exhausted. For the processed indices, \eqref{eq:no-hit} follows from
\begin{equation*}
  \min\bigl(M, \cS_A(r)\bigr) \Le \sum_i p_i \Le M + 1, \qquad
  \varrho := \prod_i (1 - p_i) \Le \exp\biggl(-\sum_i p_i\biggr).
\end{equation*}

For each processed index $i$, select all words whose earlier entries avoid $U_j$ ($j < i$) and whose $i$th entry lies in $S_i$, with remaining entries and suffix in $B$ arbitrary. Every word first hitting $U_i$ at index $i$ is covered by a move in coordinate $i$, at total relative cost at most
\begin{equation*}
  \sum_i \biggl(\prod_{j < i} (1 - p_j)\biggr) \frac{\card{S_i}}{\card{V(G_i)}}
  \Le \frac{1}{r} \sum_i \biggl(\prod_{j < i} (1 - p_j)\biggr) p_i
  = \frac{1 - \varrho}{r}.
\end{equation*}
If $\varrho = 0$, every word is already covered and we set $A' := A$.

If $\varrho > 0$, delete $U_i$ from each processed factor and pass to the spanning subgraph of Lemma~\ref{lem:delete}, keeping unprocessed factors unchanged. The resulting product $A'$ has order $\varrho \card{V(A)}$ and all its edges belong to $A$, so covering $V(A') \times S$ in $A' \square B$ covers all remaining target words at relative cost $\varrho g(A', B; S)$, giving \eqref{eq:hit}. By Lemma~\ref{lem:delete}, $E_2(A') \Le 2 E_2(A)$, and by Cauchy--Schwarz the total loss in mean degree is at most
\begin{equation*}
  4 \sum_i \sqrt{p_i \E[d_i^2]}
  \Le 4\sqrt{E_2(A) \sum_i p_i}
  \Le 4\sqrt{(M + 1) E_2(A)},
\end{equation*}
proving \eqref{eq:retained}.
\end{proof}

\subsection{The saving in the cover and proof of Theorem~\ref{thm:criterion}}\label{subsec:saving}

Under \eqref{eq:gap}, put $\mu := \bar{d}(H)$ and $R := E_2(H) / \mu \Ge 1$, and define $K, D_*, p$ by \eqref{eq:scales}; then $\mu \to \infty$ and
\begin{equation}\label{eq:small-moment}
  K \longrightarrow \infty, \qquad
  \frac{D_*}{1 + \mu} = K^{-1/2} \longrightarrow 0, \qquad
  \frac{E_2(H)}{(1 + \mu)^2} \longrightarrow 0, \qquad
  (1 + \mu) e^{-\mu / R} \longrightarrow 0.
\end{equation}

\begin{proposition}\label{prop:saving}
For each fixed $\delta > 0$ along any sequence with $\bar{d}(H) > 0$ satisfying \eqref{eq:gap},
\begin{equation}\label{eq:saving}
  \cD(H) \Le 1 - \frac{\delta}{1 + \delta}\bigl(1 - e^{-\cS_\delta(H)}\bigr) + o(1).
\end{equation}
\end{proposition}

\begin{proof}
Set $r := (1 + \delta)(1 + \mu)$, and fix $M > 0$, an integer $s \Ge 2$, and $0 < \theta < 1/16$ with $4 s \theta \Le 1$. Each factor has mean degree at most $D_*$, and $s(\theta(1 + \mu) + D_*) \Le \mu$ eventually by \eqref{eq:small-moment}. Form $s$ disjoint groups of factors, closing each as soon as its mean degree reaches $\theta(1 + \mu)$. Their surplus sums \eqref{eq:surplus} at threshold $r$ are nonnegative and sum to at most $\cS_\delta(H)$. Take a group with smallest surplus sum as $B$ and let $A$ be the product of all remaining factors. For sufficiently large $\mu$,
\begin{equation*}
  \theta(1 + \mu) \Le \bar{d}(B) \Le 2\theta(1 + \mu), \qquad
  1 + \bar{d}(A) \Ge (1 - 2\theta)(1 + \mu), \qquad
  \cS_A(r) \Ge (1 - 1/s) \cS_\delta(H).
\end{equation*}
Apply Lemma~\ref{lem:first-coordinate} to $A$ with parameters $r, M$ to obtain $\varrho$ and $A'$. By \eqref{eq:retained}, $E_2(A') \Le 2 D_*^2$, and $1 + \bar{d}(A') \Ge (1 - 3\theta)(1 + \mu)$ eventually since $4\sqrt{M + 1}\, D_* = o(1 + \mu)$.

Mark $B$ independently at probability $p$ as in \eqref{eq:mark} and let $S \subseteq V(B)$ be the set of suffixes covered by the marks. Apply \eqref{eq:hit} to $A$ and then Proposition~\ref{prop:partial} to the residual product $A'$ with parameter $2 D_*$ (which is admissible since $E_2(A') \Le (2 D_*)^2$), $k = 6$, and $\eps = \theta$; taking expectations yields
\begin{equation*}
  (1 + \mu) \E[g(A, B; S)]
  \Le \frac{1 - \varrho}{1 + \delta} + \varrho \frac{1 + \theta}{1 - 3\theta}
      + (1 + \mu) C_{\theta, 6} \biggl(\frac{2 D_*}{(1 - 3\theta)(1 + \mu)}\biggr)^6 p.
\end{equation*}
The last term vanishes by \eqref{eq:power-error} of Lemma~\ref{lem:suffix}, while the first two terms sum to at most $1 - \delta(1 - \varrho)/(1 + \delta) + 8\theta$. At each suffix missed by the marks, place a minimum dominating set in its copy of the original product $A$. By \eqref{eq:mark}, \eqref{eq:suffix-error}--\eqref{eq:both-error} of Lemma~\ref{lem:suffix}, and \eqref{eq:small-moment}, the expected normalized cost of these copies is at most $(1 + \mu) p(1 - p) L_B(p) + (1 + \mu)(1 - p)^2 L_H(p) = o(1)$.

Set $z := \cS_\delta(H)$. By \eqref{eq:no-hit} and the choice of $B$, using $\min(M, (1 - 1/s) z) \Ge (1 - 1/s) \min(M, z)$ and the $1$-Lipschitz property of $x \mapsto e^{-x}$ on $[0, \infty)$,
\begin{equation*}
  \varrho \Le e^{-\min(M, (1 - 1/s) z)} \Le e^{-z} + e^{-M} + \frac{M}{s}.
\end{equation*}
Substituting this into the expected total cost gives the right-hand side of \eqref{eq:saving} up to an error of at most $8\theta + e^{-M} + M/s$. Taking $M$ large, then $s$ large, then $\theta$ small makes this error arbitrarily small.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:criterion}]
If $\cD(H) \to 1$, then Proposition~\ref{prop:saving} forces $1 - e^{-\cS_\delta(H)} \to 0$, and hence $\cS_\delta(H) \to 0$, for every fixed $\delta > 0$. Conversely, if $\cS_\delta(H) \to 0$ for every $\delta > 0$, then Lemma~\ref{lem:loss} and \eqref{eq:small-moment} give $\liminf \cD(H) \Ge 1 / (1 + \delta)$ while Proposition~\ref{prop:saving} gives $\limsup \cD(H) \Le 1$. Letting $\delta \downarrow 0$ concludes the proof.
\end{proof}

\section{Nonattainment and varying base graphs}\label{sec:examples}

The preceding two sections determine the asymptotic extremal envelopes under moment budgets (Theorem~\ref{thm:extrema}) and the factor-level condition for convergence to $1$ under a second-moment gap (Theorem~\ref{thm:criterion}). We now test the boundaries of both results: we prove nonattainment of the extremal envelopes, construct varying connected base-graph families showing that the positive surplus slack in Theorem~\ref{thm:criterion} is necessary, that standard local degree statistics do not determine the limiting density, and that the second-moment gap cannot simply be omitted, and combine these families to prove Theorem~\ref{thm:values}.

\subsection{Nonattainment of the extremal envelopes}\label{subsec:nonattainment}

Both suprema in Theorem~\ref{thm:extrema} can fail to be attained. We use the inequality of \citet[Theorem~1]{CS00} in the normalized form
\begin{equation}\label{eq:clark}
  g(X \square Y) \Ge \frac{g(X) g(Y)}{2}.
\end{equation}
For completeness, let $\{x_1, \dots, x_k\}$ be a minimum dominating set of $X$ and partition $V(X)$ into sets \mbox{$P_i \subseteq N_X[x_i]$}. For a dominating set $Z$ of $X \square Y$, let $S_i$ be the projection of $Z \cap (P_i \times V(Y))$ onto $Y$ and set
\begin{equation*}
  T_i := V(Y) \setminus \bigcup_{y \in S_i} N_Y[y].
\end{equation*}
Then $\gamma(Y) \Le \card{S_i} + \card{T_i}$ for each $i$ and $\sum_{i=1}^k \card{S_i} \Le \card{Z}$. For each $y \in V(Y)$, the projection of $Z \cap (V(X) \times \{y\})$ onto $X$, together with $\{x_i : y \notin T_i\}$, dominates $X$; minimality of $k$ therefore gives
\begin{equation*}
  \card{\{i : y \in T_i\}} \Le \card{Z \cap (V(X) \times \{y\})}.
\end{equation*}
Summing over $y \in V(Y)$ yields $\sum_{i=1}^k \card{T_i} \Le \card{Z}$, and consequently
\begin{equation*}
  k \gamma(Y) \Le \sum_{i=1}^k \bigl(\card{S_i} + \card{T_i}\bigr) \Le 2\card{Z},
\end{equation*}
proving \eqref{eq:clark}.

\begin{proposition}\label{prop:nonattainment}
For every positive rational $\mu$, the supremum over $\cC(\mu, D)$ is unattained whenever $D \Ge 8\mu$, and the supremum over $\cM(\mu, R)$ is unattained whenever $\lfloor R \rfloor \Ge 8\mu$.
\end{proposition}

\begin{proof}
In the second case set $D := \lfloor R \rfloor$. In either class, a single factor having a fraction $\mu / D$ of its vertices in disjoint cliques of order $D + 1$ and the rest isolated has dominating fraction $1 - \mu / (D + 1) > 7/8$.

It suffices to show that any admissible product $H$ with $g(H) > 7/8$ can be strictly improved. Choose a factor $G$ with at least one edge, write $H = A \square G$, let $X \subseteq G$ be induced by its non-isolated vertices, and set
\begin{equation*}
  a := \frac{\card{V(X)}}{\card{V(G)}} > 0, \qquad
  F_j := g(A \square X^{\square j}) \qquad (0 \Le j \Le 2).
\end{equation*}
Placing a dominating set of $A$ at every vertex of $G$ gives $F_0 \Ge g(H) > 7/8$. Because $X$ has no isolated vertices, a maximal independent set of $X$ and its complement both dominate $X$, so $F_1 \Le g(X) \Le 1/2$. By~\eqref{eq:clark}, $F_2 \Ge F_1 g(X) / 2 \Ge F_1^2 / 2$, whence
\begin{equation*}
  2 F_1 - F_2 \Le 2 F_1 - \frac{F_1^2}{2} \Le \frac{7}{8} < F_0.
\end{equation*}
Form $G'$ by adding $\card{V(G)}$ isolated vertices to $G$, and replace $G$ by $G' \square G'$ to obtain $H'$. Each copy of $G'$ has half the mean degree and half the degree second moment of $G$ with the same maximum degree, so $H'$ remains in the same class with unchanged average degree $\mu$. Splitting into disjoint components according to isolated letters gives $g(H) = (1 - a) F_0 + a F_1$, whereas
\begin{equation*}
  g(H') = \Bigl(1 - \frac{a}{2}\Bigr)^2 F_0 + a\Bigl(1 - \frac{a}{2}\Bigr) F_1 + \frac{a^2}{4} F_2.
\end{equation*}
The strict increase is
\begin{equation*}
  g(H') - g(H) = \frac{a^2}{4}(F_0 - 2 F_1 + F_2) > 0,
\end{equation*}
increasing $\cD(H)$ as well.
\end{proof}

For the infimum over $\cM(\mu, R)$, we first establish strict monotonicity of the domination numbers of hypercubes $Q_j := K_2^{\square j}$.

\begin{lemma}\label{lem:cube}
For every integer $j \Ge 4$, $\gamma(Q_j) > \gamma(Q_{j-1})$.
\end{lemma}

\begin{proof}
Choose $r \Ge 2$ with $2^r \Le j < 2^{r+1}$. Placing a binary Hamming code on $2^r - 1$ coordinates of $Q_{j-1}$ and leaving the remaining coordinates free gives
\begin{equation*}
  \gamma(Q_{j-1}) \Le 2^{j - 1 - r} \Le \frac{2^j}{j + 1} \Le \gamma(Q_j).
\end{equation*}

The middle inequality is strict unless $j = 2^{r+1} - 1$; in that remaining case, it suffices to show \mbox{$g(Q_{2^{r+1} - 2}) < 2^{-r}$} for all $r \Ge 2$. For $r = 2$ ($Q_6$), partition the six coordinates into two triples and select all words whose ordered pair of Hamming weights belongs to
\begin{equation*}
  \bigl\{(0, 1), (1, 3), (2, 0), (3, 2)\bigr\}.
\end{equation*}
In the grid $\{0, 1, 2, 3\}^2$, these four points have pairwise Manhattan distance at least $3$ and closed neighborhoods of size $4$, covering the entire grid; every grid step is realized by a single bit flip, so the $12$ selected words dominate $Q_6$ and give $g(Q_6) \Le 12 / 64 < 1/4$.

We now apply the doubling construction recorded in \citet[Lemma~1]{DH24}. Writing $\pi(\mathbf{x}) \in \F_2$ for the parity of $\mathbf{x} \in \F_2^k$, a dominating set $C$ of $Q_k$ induces the subset of $Q_{2k+1}$ given by
\begin{equation*}
  \bigl\{(\mathbf{x}, \mathbf{x} + \mathbf{v}, \pi(\mathbf{x})) : \mathbf{x} \in \F_2^k,\ \mathbf{v} \in C\bigr\}.
\end{equation*}
Any word $(\mathbf{x}, \mathbf{y}, b)$ with $\mathbf{x} + \mathbf{y} \in C$ is covered by flipping $b$ if needed; otherwise some bit flip moves $\mathbf{x} + \mathbf{y}$ into $C$, and applying that flip in $\mathbf{y}$ when $b = \pi(\mathbf{x})$ and in $\mathbf{x}$ otherwise covers $(\mathbf{x}, \mathbf{y}, b)$. Leaving one extra coordinate free yields $g(Q_{2k+2}) \Le g(Q_k) / 2$. Iterating from $k = 6$ proves $g(Q_{2^{r+1} - 2}) < 2^{-r}$ for all $r \Ge 2$.
\end{proof}

\begin{proposition}\label{prop:no-min}
For every rational $\mu > 3$ and every real $R \Ge 1$, any product attaining the infimum over $\cM(\mu, R)$ must satisfy $E_2(H) = R\mu$. In particular, the infimum is unattained for every irrational $R > 1$.
\end{proposition}

\begin{proof}
Suppose a minimizer $H$ satisfies $E_2(H) < R\mu$. Choose an arbitrary factor $G$ of $H$ and write $H = A \square G$. We claim that for every graph $Y$ with $\bar{d}(Y) = \bar{d}(G)$,
\begin{equation}\label{eq:mix}
  g(H) \Le g(A \square Y).
\end{equation}
Indeed, replacing $G$ by a disjoint union of copies of $G$ and $Y$ in which a small rational fraction $b \in (0, 1)$ of vertices lie in copies of $Y$ preserves $\bar{d}(H) = \mu$ and remains within the strict budget $E_2 < R\mu$ for sufficiently small $b$, while changing the dominating fraction to $(1 - b) g(H) + b g(A \square Y)$; minimality gives the claim.

If $\bar{d}(G) \Ge 2$, then for arbitrarily large orders $m$ with $\bar{d}(G) m / 2 \in \Z$ we can add edges between the leaves of an $m$-vertex star to form a graph $Y$ of mean degree $\bar{d}(G)$ dominated by a single vertex, giving \mbox{$g(A \square Y) \Le 1/m$} and contradicting~\eqref{eq:mix}. Hence $\bar{d}(G) < 2$. For all large integers $d$, taking a graph $Y$ with a fraction \mbox{$b_d := \bar{d}(G)(d + 1)/(2d) \Le 1$} of vertices in disjoint $d$-leaf stars and the rest isolated has mean degree $\bar{d}(G)$; covering star copies at their centers and isolated slices with optimal covers of $A$ gives, by \eqref{eq:mix},
\begin{equation*}
  g(H) \Le (1 - b_d) g(A) + \frac{b_d}{d + 1} \longrightarrow \Bigl(1 - \frac{\bar{d}(G)}{2}\Bigr) g(A).
\end{equation*}
Conversely, on each connected component $T$ of $G$, any dominating set of $A \square T$ projects onto a dominating set of $A$. Because $G$ has at least $\card{V(G)} - \card{E(G)}$ components,
\begin{equation*}
  \gamma(H) \Ge \bigl(\card{V(G)} - \card{E(G)}\bigr) \gamma(A) = \card{V(G)}\Bigl(1 - \frac{\bar{d}(G)}{2}\Bigr) \gamma(A).
\end{equation*}
Equality must hold throughout, so every component $T$ of $G$ is a tree satisfying $\gamma(A \square T) = \gamma(A)$.

Let $T$ be a component of $G$ with $\card{V(T)} \Ge 2$. A minimum dominating set of $A \square T$ projects bijectively onto a minimum dominating set $Z$ of $A$. Every $x \notin Z$ must have at least $\card{V(T)}$ neighbors in $Z$ (one per letter of $T$), so $Z$ is independent; otherwise deleting one of two adjacent vertices in $Z$ would still dominate $A$. Consequently, for each $x \in Z$, the unique center $(x, v)$ in the slice $\{x\} \times V(T)$ dominates the entire slice, so $v$ is adjacent in $T$ to every other vertex of $T$. Since $\bar{d}(A) = \mu - \bar{d}(G) > 0$, some $x \notin Z$ exists, forcing every vertex of $T$ to occur as the second coordinate of a center and thus be adjacent to every other vertex of $T$; since $T$ is a tree with at least two vertices, $T = K_2$.

Because $G$ was arbitrary, every factor of $H$ has maximum degree at most $1$. Let $j$ be the number of factors containing an edge, so $j \Ge \mu > 3$, and pick $G$ among them. We have $\gamma(A \square K_2) = \gamma(A)$, and since $\gamma(B \square K_2) \Ge \gamma(B)$ on every connected component $B$ of $A$, equality holds on every component of $A$. One component of $A$ is $Q_{j-1}$ (formed by taking one edge from each remaining edge-bearing factor and one vertex from each edgeless factor), yielding $\gamma(Q_j) = \gamma(Q_{j-1})$ and contradicting Lemma~\ref{lem:cube}. Thus $E_2(H) = R\mu$, which is impossible for irrational $R$ because $E_2(H)$ and $\mu$ are rational.
\end{proof}

\subsection{Trees with growing hubs}\label{subsec:trees}

Figure~\ref{fig:constructions} summarizes the three varying-base graph families constructed in Subsections~\ref{subsec:trees}--\ref{subsec:bridge}. Trees with uniformly bounded degree second moment can realize any limiting density in $(0, 1]$.

\begin{figure}[!htb]
\centering
\includegraphics[width=0.84\textwidth]{figures/fig4_constructions.pdf}
\caption{Varying-base graph constructions of Section~\ref{sec:examples}: (a) growing-hub tree $T_n$ (Proposition~\ref{prop:trees}); (b) bridge graph $G_m$ joining $K_m$ to $P_m$ by a single edge (Proposition~\ref{prop:bridge}); (c) paired connected graphs $G_n$ and $G'_n$ with identical degree data (Proposition~\ref{prop:pairs}).}
\label{fig:constructions}
\end{figure}

\begin{proposition}\label{prop:trees}
Fix $a, c > 0$ and choose positive integers $m \sim 2 a n$ and $N \sim n m / c$. For all sufficiently large $n$, join the center of a star on $m$ vertices by a single edge to an endpoint of a disjoint path on $N - m$ vertices. The resulting tree $T_n$ has uniformly bounded degree second moment and satisfies
\begin{equation*}
  \cD(T_n^{\square n}) \longrightarrow e^{-c} + (1 - e^{-c}) \min(1, 1/a) \qquad (n \to \infty).
\end{equation*}
\end{proposition}

\begin{proof}
The star center has degree $m$ and all other vertices have degree at most $2$, so $\bar{d}(T_n) = 2 - 2/N$ and $\E[d_{T_n}^2] \Le 4 + m^2 / N = O_{a, c}(1)$. For $H := T_n^{\square n}$, we have $\bar{d}(H) = n(2 - 2/N) \sim 2n$ and $E_2(H) = O_{a, c}(n)$. Setting $h := \bigl(1 + \bar{d}(H)\bigr)^{3/4}$ in \eqref{eq:typical}, the atypical fraction vanishes by Lemma~\ref{lem:typical}. Let $\mathcal{E}$ be the event that a uniform word has at least one letter adjacent to the star center (including the attached path endpoint), so
\begin{equation*}
  \Prob(\mathcal{E}) = 1 - (1 - m / N)^n \longrightarrow 1 - e^{-c}.
\end{equation*}

Define $w(\mathbf{x})$ to be $0$ on atypical words, $1/\bigl(1 + \bar{d}(H) + 2h\bigr)$ on typical words outside $\mathcal{E}$, and the smaller of $1/\bigl(1 + \bar{d}(H) + 2h\bigr)$ and $1/m$ on typical words in $\mathcal{E}$. A center without a letter of degree exceeding $h$ covers weight at most $1$ by Lemma~\ref{lem:typical}. Because $m > h > 2$ eventually, any other center reaching a typical word contains exactly one star center and must change it, covering at most $m$ typical words, all lying in $\mathcal{E}$. Thus \eqref{eq:dual} applies, and multiplying $\E[w]$ by $1 + \bar{d}(H)$ yields the lower limit since $\bigl(1 + \bar{d}(H)\bigr)/m \to 1/a$.

For $a \Le 1$, Proposition~\ref{prop:upper} with a sufficiently large constant $R$ gives $\limsup \cD(H) \Le 1$. For $a > 1$, select every word whose first star letter is the star center (covering all words having a star letter via that first coordinate), and cover the remaining words (which induce $P_{N - m}^{\square n}$) by a minimum dominating set. Summing the geometric series gives
\begin{equation*}
  g(H) \Le \frac{1 - (1 - m/N)^n}{m} + (1 - m/N)^n g(P_{N - m}^{\square n}).
\end{equation*}
Since $g(P_{N - m}^{\square n}) \sim 1/(2n)$ by Corollary~\ref{cor:powers}(b), multiplying by $1 + \bar{d}(H) \sim 2n$ yields the matching upper limit.
\end{proof}

\begin{remark}\label{rem:slack}
The positive slack $\delta > 0$ in Theorem~\ref{thm:criterion} is necessary. For $n \Ge 2$, choosing $m := \lceil 2n + 2\sqrt{n} \rceil$ and $N := \lceil \sqrt{n}\, m \rceil$ in the same tree construction yields $\bar{d}(H) = n(2 - 2/N)$ and $E_2(H) = O(n^{3/2})$ for $H := T_n^{\square n}$, so \eqref{eq:gap} holds. Because $m / \bigl(1 + \bar{d}(H)\bigr) \to 1$, every fixed $\delta > 0$ eventually gives $\cS_\delta(H) = 0$ and hence $\cD(H) \to 1$, whereas at $\delta = 0$ the star center alone attains the maximum in \eqref{eq:surplus} and gives $\cS_0(H) = n\bigl(m - 1 - \bar{d}(H)\bigr) / N \to 1$.
\end{remark}

\subsection{Graphs with identical degree data}\label{subsec:pairs}

Two sequences of connected graphs can share not only their degree sequences, but also their edge counts for every pair of endpoint degrees and the joint distribution of vertex degree and maximum neighbor degree, while exhibiting different limiting domination densities.

\begin{proposition}\label{prop:pairs}
For any $1 < a < 2$ and $c > 0$, there exist sequences of connected graphs $G_n$ and $G'_n$ with identical degree sequences, identical numbers of edges between every pair of degrees, and identical joint distributions of vertex degree and maximum neighbor degree, such that
\begin{equation*}
  \cD(G_n^{\square n}) \longrightarrow 1, \qquad
  \cD\bigl((G'_n)^{\square n}\bigr) \longrightarrow e^{-c} + \frac{1 - e^{-c}}{a}.
\end{equation*}
\end{proposition}

\begin{proof}
Choose even $k \sim \sqrt{n}$, integer $\ell \sim a n$, and integer $N \sim n k \ell / c$ (setting $G_n = G'_n = K_2$ for finitely many small $n$). In both $G_n$ and $G'_n$, take $k$ hub vertices divided into two equal groups, a single vertex $z$ adjacent to all $k$ hubs, two sets $U_1, U_2$ of $\ell$ vertices each, $k\ell$ leaves, and a path on the remaining vertices joined at one endpoint to $z$ so that the total order is $N$. In $G_n$, join the first hub group completely to $U_1$, join the second hub group completely to $U_2$, and attach $\ell$ private leaves to each hub. In $G'_n$, join the first hub group completely to $U_1 \cup U_2$ and attach $2\ell$ private leaves to each hub of the second group. In both graphs every hub has degree $2\ell + 1$, every vertex of $U_1 \cup U_2$ has degree $k/2$, $z$ has degree $k + 1$, there are $k\ell$ hub-to-$(U_1 \cup U_2)$ edges and $k\ell$ hub-to-leaf edges, and the maximum neighbor degree at every vertex agrees for large $n$.

In either graph, the path has $N - O(k\ell)$ vertices and there are $O(k\ell)$ other edges, so $\bar{d} \to 2$ and the second moment is $O\bigl(1 + (k \ell^2 + \ell k^2)/N\bigr) = O(1)$; hence $\bar{d} \sim 2n$ and $E_2 = O(n)$ for both powers, giving \eqref{eq:gap}.

For $G_n^{\square n}$ and any fixed $\delta > 0$, at threshold $r = (1 + \delta)\bigl(1 + \bar{d}(G_n^{\square n})\bigr)$ every non-hub has degree at most $r$ for large $n$ and may be omitted from a maximizing set in \eqref{eq:surplus}. Any set of $u$ hubs has at most $2\ell + 1 + \ell u$ neighbors; since $\ell < 1 + \bar{d}(G_n^{\square n})$ eventually, $\cS_\delta(G_n^{\square n}) \Le n(2\ell + 1)/N = o(1)$, and Theorem~\ref{thm:criterion} gives $\cD(G_n^{\square n}) \to 1$.

For $H' := (G'_n)^{\square n}$, set $h := \bigl(1 + \bar{d}(H')\bigr)^{3/4}$ in \eqref{eq:typical}. Eventually $k + 1 < h < 2\ell + 1$, so the hubs are the unique letters of degree exceeding $h$. Let $\mathcal{E}$ be the event that a uniform word contains a private leaf or a letter in $U_1 \cup U_2 \cup \{z\}$. Since letters in $U_1 \cup U_2 \cup \{z\}$ have probability at most $n(2\ell + 1)/N = o(1)$,
\begin{equation*}
  \Prob(\mathcal{E}) = 1 - \Bigl(1 - \frac{k\ell}{N}\Bigr)^n + o(1) \longrightarrow 1 - e^{-c},
\end{equation*}
and every typical word reached by changing a hub letter belongs to $\mathcal{E}$. Repeating the weight argument of Proposition~\ref{prop:trees} with this event $\mathcal{E}$ and $2\ell + 1$ in place of $m$ gives the lower bound because \mbox{$\bigl(1 + \bar{d}(H')\bigr)/(2\ell + 1) \to 1/a$}. For the upper bound, cover words containing a private leaf by selecting all words with no earlier private leaf and a hub of the second group at that position, at relative cost at most
\begin{equation*}
  \frac{k}{2N} \sum_{i=1}^n \Bigl(1 - \frac{k\ell}{N}\Bigr)^{i-1} = \frac{1 - (1 - k\ell/N)^n}{2\ell},
\end{equation*}
and cover words without private leaves using a minimum dominating set of the $n$th power of the graph with private leaves deleted. Deleting $k\ell = o(N)$ vertices and edges keeps the mean degree asymptotic to $2$ and the second moment bounded, so Proposition~\ref{prop:upper} bounds the remaining dominating fraction by $(1 + o(1))/(2n)$. Multiplying by $(1 - k\ell/N)^n$, adding the first cost, and scaling by $1 + \bar{d}(H') \sim 2n$ gives the upper limit.
\end{proof}

\subsection{Bridge graphs}\label{subsec:bridge}

\begin{proposition}\label{prop:bridge}
Join a clique on $m$ vertices by a single edge to an endpoint of a disjoint path on $m$ vertices, and denote the resulting graph by $G_m$. For $H := G_m^{\square n}$, as $m, n \to \infty$ at arbitrary relative rates,
\begin{equation}\label{eq:bridge}
  \cD(H) = 1 + \frac{1 + \bar{d}(H)}{(2n + 1) 2^n} + o(1), \qquad
  \bar{d}(H) = \frac{n(m + 1)}{2}.
\end{equation}
\end{proposition}

\begin{proof}
Each factor has $2m$ vertices and $\binom{m}{2} + m$ edges, giving $\bar{d}(H) = n(m + 1)/2$. Let $Z(\mathbf{x})$ count the clique letters in a uniform word $\mathbf{x}$, so $Z \sim \mathrm{Bin}(n, 1/2)$. Assign weights
\begin{equation*}
  w(\mathbf{x}) := \frac{\ind_{\{Z(\mathbf{x}) = 0\}}}{2n + 1} + \frac{\ind_{\{Z(\mathbf{x}) \Ge 3\}}}{1 + d_H(\mathbf{x}) + m}.
\end{equation*}
A center with $Z \Le 1$ reaches only words with $Z \Le 2$: if $Z = 0$ it covers at most $2n + 1$ words with $Z = 0$, and if $Z = 1$ it covers at most one such word across the bridge edge. A center $\mathbf{y}$ with $Z(\mathbf{y}) \Ge 2$ cannot reach $Z = 0$, and every word in $N_H[\mathbf{y}]$ has degree at least $d_H(\mathbf{y}) - m$. Thus \eqref{eq:dual} holds, and Cauchy--Schwarz gives
\begin{equation*}
  \cD(H) \Ge \bigl(1 + \bar{d}(H)\bigr) \E[w]
  \Ge \frac{1 + \bar{d}(H)}{(2n + 1) 2^n} + \frac{\bigl(1 + \bar{d}(H)\bigr)\, \Prob(Z \Ge 3)^2}{1 + \bar{d}(H) + m}.
\end{equation*}
The second term tends to $1$ since $m / \bigl(1 + \bar{d}(H)\bigr) \Le 2 / n$ and
\begin{equation*}
  \Prob(Z \Le 2) \Le 4 \E[2^{-Z}] = 4(3/4)^n.
\end{equation*}

For the upper bound, partition $V(H)$ according to the set of clique coordinates. Fix $\eps > 0$. By Corollary~\ref{cor:codes}(a), there exists $J \Ge 1/\eps$ such that for all $j \Ge J$ and $m \Ge 2$,
\begin{equation*}
  g(K_m^{\square j}) \Le \frac{1 + \eps}{1 + j(m - 1)} \Le \frac{(1 + \eps)^2}{(j + 1)(m - 1)}.
\end{equation*}
Covering the clique coordinates in each part with $Z \Ge J$ while holding path letters fixed yields normalized cost at most $(1 + \eps)^2 \bigl(1 + \bar{d}(H)\bigr) \E\bigl[(Z + 1)^{-1}\bigr] / (m - 1)$. Using $\E\bigl[(Z + 1)^{-1}\bigr] = (2 - 2^{-n})/(n + 1)$, this upper bound tends to $(1 + \eps)^2$. For $1 \Le Z < J$, fixing one clique letter and varying the others uses a fraction $1/m$ of each part, contributing at most
\begin{equation*}
  \frac{1 + \bar{d}(H)}{m}\,\Prob(Z < J) = O_J\bigl(n (3/4)^n\bigr) = o(1).
\end{equation*}

On the remaining part $Z = 0$, number the path vertices $0, \dots, m - 1$ consecutively and color by $\sum_{i=1}^n i x_i \bmod (2n + 1)$. Every word without a path-endpoint letter sees all $2n + 1$ residues in its closed neighborhood, so selecting a smallest color class together with all words containing an endpoint letter uses at most a fraction $1/(2n + 1) + 2n/m$ of this part. The endpoint words add normalized cost at most $2n\bigl(1 + \bar{d}(H)\bigr) / (m 2^n) = O(n^2 / 2^n)$. Adding the three pieces and letting $\eps \downarrow 0$ proves \eqref{eq:bridge}.
\end{proof}

Notice that in Proposition~\ref{prop:bridge}, $m / \bar{d}(H) \to 0$ gives $\cS_0(H) = 0$ eventually, while the extra term in \eqref{eq:bridge} satisfies $\bigl(1 + \bar{d}(H)\bigr) / \bigl((2n + 1) 2^n\bigr) \sim m / (4 \cdot 2^n)$ and diverges whenever $m / 2^n \to \infty$. In that regime \eqref{eq:gap} fails, because $\bar{d}(H)^2 / E_2(H) \sim n / 2$ whereas $\log\bigl(1 + \bar{d}(H)\bigr) \Ge n \log 2$ eventually.

\subsection{Prescribed density sequences}\label{subsec:values}

Combining Propositions~\ref{prop:trees} and~\ref{prop:bridge} shows that allowing a connected base graph to vary with the dimension removes all restrictions on the limiting density.

\begin{theorem}\label{thm:values}
For every $\eps > 0$ there exists an integer $n_0 \Ge 2$ such that, for every $n \Ge n_0$ and every real $r \Ge 0$, there is a connected graph $G$ of order at least $n$ satisfying
\begin{equation}\label{eq:values}
  \card{\cD(G^{\square n}) - r} < \eps,
\end{equation}
and for $0 \Le r \Le 1$ one may take $G$ to be a tree. In particular, for every sequence $r_n \Ge 0$ there exist connected graphs $G_n$ of order at least $\max(2, n)$ such that $\cD(G_n^{\square n}) - r_n \to 0$, with $G_n$ a tree whenever $r_n \Le 1$.
\end{theorem}

\begin{proof}
For fixed $0 < r \Le 1$, taking $a := (2 - r) / r \Ge 1$ and $c := -\log(r / 2) > 0$ in Proposition~\ref{prop:trees} gives $e^{-c} + (1 - e^{-c}) / a = r$, with trees of order growing quadratically in $n$. Choose an integer $k > 2 / \eps$. Since the grid is finite, for all sufficiently large $n$ each grid point $1/k, 2/k, \dots, 1$ is approximated within $\eps / 2$ by $\cD(T^{\square n})$ for a tree $T$ of order at least $n$, covering all $r \in [0, 1]$ within $\eps$.

For $r \Ge 1$ and $n \Ge 2$, define
\begin{equation*}
  x := \frac{2(r - 1)(2n + 1) 2^n}{n}, \qquad
  m := n + \lceil x \rceil,
\end{equation*}
and take $G_m$ from Proposition~\ref{prop:bridge} (connected, order $2m \Ge 2n$). Setting $H := G_m^{\square n}$ and using $n \Le m - x < n + 1$,
\begin{equation*}
  0 \Le 1 + \frac{1 + \bar{d}(H)}{(2n + 1) 2^n} - r
  = \frac{1 + n(m - x + 1)/2}{(2n + 1) 2^n}
  \Le \frac{n + 2}{2^n}.
\end{equation*}
Because the $o(1)$ error in \eqref{eq:bridge} is uniform over $m \Ge n$, both errors vanish uniformly in $r \Ge 1$, proving~\eqref{eq:values}.

Finally, for any sequence $r_n \Ge 0$, selecting at each $n$ a connected graph $G_n$ of order at least $\max(2, n)$ (and a tree when $r_n \Le 1$; a path is always admissible) whose error $\card{\cD(G_n^{\square n}) - r_n}$ lies within $1/(n + 1)$ of the infimum yields $\cD(G_n^{\square n}) - r_n \to 0$.
\end{proof}

\section{Formal verification in Lean~4}\label{sec:verification}

Theorems~\ref{thm:products}, \ref{thm:extrema}, \ref{thm:criterion}, and~\ref{thm:values}, Corollaries~\ref{cor:powers}, \ref{cor:codes}, \ref{cor:connected}, and~\ref{cor:thresholds}, and Propositions~\ref{prop:nonattainment}--\ref{prop:bridge} are formally verified in Lean~4.34.1 against Mathlib (pinned revision \texttt{d13f23b723b8}). The project has $288$ modules across six libraries (\texttt{ADCP}, \texttt{Power}, \texttt{General}, \texttt{Mixed}, \texttt{Supplement}, and \texttt{Covering}), compiled with warnings treated as errors.

Verification runs two separate kernel checks. First, a standalone replay script collects $151$ selected public theorems together with their transitive dependencies, comprising $60\,827$ declarations in total, and replays them in an empty Lean kernel environment at trust level zero, confirming that no \texttt{sorry}, \texttt{unsafe}, or \texttt{partial} declaration occurs and that only the three standard axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}) are used. Second, \texttt{leanchecker} verifies all $288$ compiled library modules. Ten audit files inspect the $151$ public statements and their axioms, and nine additional independent probe files check axioms and compare the library definitions with independently formulated graph-power and Hamming covering problems using sets of tuples and \texttt{Nat.find}. Table~\ref{tab:lean} lists representative verified Lean declarations under the \texttt{ADCP} namespace for the main statements of this paper.

\begin{table}[!htb]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{4.8cm}@{}}
\toprule
\textbf{Paper statement} & \textbf{Lean declaration(s) (in \texttt{ADCP})} & \textbf{Module} \\
\midrule
Theorem~\ref{thm:products} & \texttt{Mixed.uniform\_mixed\_density} & \texttt{Mixed/Results/Limit.lean} \\
Corollary~\ref{cor:powers}(a) & \texttt{adcp\_explicit}, \texttt{dominationNumber\_boxPower\_asymptotic} & \texttt{General.lean} \\
Corollary~\ref{cor:powers}(b) & \texttt{Mixed.uniform\_grid\_density} & \texttt{Mixed/Examples/Grid.lean} \\
Corollary~\ref{cor:codes}(a) & \texttt{Codes.radius\_one\_uniform}, \texttt{Codes.radius\_one\_limit}, \texttt{Codes.sphere\_covering\_bound} & \texttt{Covering/Limit.lean}, \texttt{Covering/UnitBalls.lean} \\
Corollary~\ref{cor:codes}(b) & \texttt{Mixed.hamming\_small\_max} & \texttt{Supplement/Statements.lean} \\
Corollary~\ref{cor:connected} & \texttt{Mixed.uniform\_connected\_mixed\_density}, \texttt{Mixed.connected\_equivalent\_domination} & \texttt{Mixed/Connected/Limit.lean}, \texttt{Mixed/Connected/Power.lean} \\
Theorem~\ref{thm:extrema} & \texttt{Mixed.moment\_supremum}, \texttt{Mixed.cap\_supremum}, \texttt{Mixed.moment\_infimum} & \texttt{Mixed/Extremal/Upper.lean}, \texttt{Mixed/Extremal/Infimum.lean} \\
Corollary~\ref{cor:thresholds} & \texttt{Mixed.cap\_threshold}, \texttt{Mixed.moment\_threshold} & \texttt{Mixed/Extremal/Threshold.lean}, \texttt{Mixed/Extremal/Infimum.lean} \\
Theorem~\ref{thm:criterion} & \texttt{Mixed.gap\_criterion} & \texttt{Supplement/Statements.lean} \\
Proposition~\ref{prop:nonattainment} & \texttt{Mixed.sSup\_capRange\_notMem}, \texttt{Mixed.sSup\_momentRange\_notMem} & \texttt{Supplement/Supremum/\allowbreak Nonattainment.lean} \\
Proposition~\ref{prop:no-min} & \texttt{Mixed.moment\_minimizer\_saturates}, \texttt{Mixed.moment\_inf\_not\_mem\_irrational} & \texttt{Supplement/Infimum/\allowbreak Nonattainment.lean} \\
Proposition~\ref{prop:trees} & \texttt{Mixed.varying\_trees} & \texttt{Supplement/Trees/Limit.lean} \\
Proposition~\ref{prop:pairs} & \texttt{Mixed.equal\_degree\_data} & \texttt{Supplement/Paired/Result.lean} \\
Proposition~\ref{prop:bridge} & \texttt{Mixed.Bridge.bridge\_density} & \texttt{Supplement/Bridge/Limit.lean} \\
Theorem~\ref{thm:values} & \texttt{Mixed.uniform\_connected\_values}, \texttt{Mixed.prescribed\_connected\_values} & \texttt{Supplement/Spectrum/Values.lean} \\
\bottomrule
\end{tabularx}
\caption{Correspondence between the main theorems, corollaries, and propositions of the paper and representative verified Lean~4 declarations in the \texttt{ADCP} namespace.}
\label{tab:lean}
\end{table}

\section{Conclusion}\label{sec:conclusion}

For Cartesian products of finite simple graphs with uniformly bounded factor maximum degree, Theorem~\ref{thm:products} proves that the logarithmic inflation of general graph domination disappears as $\bar{d}(H) \to \infty$: uniformly over all factor lists of bounded maximum degree, without assumptions on regularity, connectivity, factor orders, or isolated vertices, the domination number is asymptotic to the sphere-covering scale $\card{V(H)}/\bigl(1 + \bar{d}(H)\bigr)$. This determines the leading asymptotics of $\gamma(G^{\square n})$ for every fixed graph $G$ and of high-dimensional grids (Corollary~\ref{cor:powers}), and extends connected domination asymptotics from hypercubes to arbitrary bounded-degree connected products (Corollary~\ref{cor:connected}). Removing the fixed maximum-degree cap through the prefix--suffix estimate of Proposition~\ref{prop:partial} also settles the covering half of Solov'eva's non-prime-power problem \citep{Soloveva09} uniformly over all alphabet sizes $q \Ge 2$, as well as mixed Hamming spaces with $\max_i (q_i - 1)/\bigl(1 + \bar{d}(H)\bigr) \to 0$ (Corollary~\ref{cor:codes}). Beyond bounded degrees, Theorem~\ref{thm:extrema} and Corollary~\ref{cor:thresholds} determine the asymptotic extremal densities and exact conditions for uniform convergence under maximum-degree and second-moment budgets, Theorem~\ref{thm:criterion} gives an exact factor-level criterion under a second-moment gap, and Section~\ref{sec:examples} establishes nonattainment, paired counterexamples, and varying-base approximations (Propositions~\ref{prop:nonattainment}--\ref{prop:bridge} and Theorem~\ref{thm:values}).

The usual finite-field Hamming construction requires a prime-power alphabet and does not directly accommodate irregular factors. Closed neighborhoods have mean size $1 + \bar{d}(H)$ and may vary in size, and repairing uncovered vertices individually at negligible additional cost requires the uncovered fraction to be $o\bigl((1 + \bar{d}(H))^{-1}\bigr)$. Our proof decouples the algebraic structure from the factor graphs. Collective fiberwise prefix--suffix repair reduces domination to constructing open-neighborhood labelings with vanishing missing-label fraction, and iterative label compression lifts block moves to affine line translations in the long coordinate (with prescribed shifts in the auxiliary coordinates) over a characteristic-two extension field whose order need not match any factor alphabet. Each compression stage runs two query-local random greedy matchings on fixed-uniformity linear hypergraphs (Sections~\ref{sec:matching}--\ref{sec:compression}): because the local dependency closure queries a bounded expected number of blocks independently of the secondary alphabet size, a random translation controls the single-coordinate transfer loss and permits a finite number of compression rounds, depending only on the prescribed accuracy, with uniformly controlled total loss. Combining this upper bound with Laplace-transform marking, linear-programming duality, and fiberwise surplus extraction yields matching bounds under unbounded degrees (Sections~\ref{sec:extrema}--\ref{sec:criterion}).

Several natural problems remain open. We obtain no explicit convergence rate in $n$ for Corollary~\ref{cor:codes}(a) (uniform in $q$ or even for fixed non-prime-power $q$) and no explicit convergence rate in $\bar{d}(H)$ for Theorem~\ref{thm:products} (since the constant $C_{\eps, k}$ in Proposition~\ref{prop:partial} is not quantified in $\eps$); determining the optimal rate of convergence to $1$ in non-prime-power Hamming spaces and general fixed graph powers remains open. Extending the method to covering radii $r \Ge 2$ in arbitrary Cartesian products and non-prime-power Hamming graphs is another natural direction, as is the complementary non-prime-power packing half of Solov'eva's problem \citep{Soloveva09}.

\subsection*{Data availability}

The paper sources, modular Pseudo Proofs exposition, complete Lean~4
formalization (\texttt{ADCP}), and verification logs are publicly available at
\mbox{\url{https://github.com/xuda-ye-math/ADCP}}.

\subsection*{Declaration of AI use}

The original proof and Lean~4 formalization were obtained with GPT~6.3~Astra,
and the manuscript revision and codebase reorganization were completed with
Gemini~4~Neon. The author has reviewed all mathematical arguments and
verification outputs, and holds full responsibility for this paper.

\bibliographystyle{plainnat}
{\setlength{\bibsep}{1.6pt plus 0.2pt}\interlinepenalty=10000
\bibliography{references}}
\end{document}